\documentclass[11pt,a4paper]{article}

\usepackage[a4paper,margin=2.25cm,headheight=22pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{fancyhdr}
\usepackage{titlesec}
\PassOptionsToPackage{hyphens}{url}
\usepackage[
  hidelinks,
  pdfauthor={},
  pdftitle={},
  pdfsubject={},
  pdfkeywords={},
  pdfcreator={},
  pdfproducer={}
]{hyperref}

\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\else
  \AtBeginDocument{%
  }
\fi

\renewenvironment{abstract}{%
  \begin{center}
  {\bfseries\normalsize Abstract}\\[0.40em]
  \begin{minipage}{0.92\textwidth}
  \fontsize{9.6pt}{11.8pt}\selectfont
  \setlength{\parskip}{0.28em}
  \setlength{\parindent}{1.2em}
  \emergencystretch=1.8em
}{%
  \end{minipage}
  \end{center}
}

\titleformat{\section}
  {\normalfont\large\bfseries}{\thesection.}{0.55em}{}
\titleformat{\subsection}
  {\normalfont\normalsize\bfseries}{\thesubsection.}{0.5em}{}
\titlespacing*{\section}{0pt}{1.55em}{0.68em}
\titlespacing*{\subsection}{0pt}{1.12em}{0.42em}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\setlist[enumerate]{itemsep=0.22em,topsep=0.32em}
\setlist[itemize]{itemsep=0.22em,topsep=0.32em}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\CO}{\mathcal{O}}

\newcommand{\Res}{\operatorname{Res}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Norm}{\operatorname{Norm}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\htdeg}{\operatorname{ht}}
\newcommand{\lc}{\operatorname{lc}}

\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\charF}{\operatorname{char}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\ub}{\_\allowbreak}

\begin{document}

\thispagestyle{plain}

\vspace*{-0.7em}
\begin{center}
  {\fontsize{14.2pt}{17.8pt}\selectfont\bfseries
  Why Prime Cycles Beat Arbitrary Points:\\[0.10em]
  Unconditional Uniqueness, Five Sharp Barriers,\\[0.10em]
  and Sheet-Algebra Partial Disclosure\\[0.10em]
  for Plain Reed-Solomon Completions}\\[0.65em]
  {\large Jonas Hertner}\\[0.18em]
  {\normalsize Independent Researcher, Zurich, Switzerland}\\[0.10em]
  {\small \texttt{jonashertner@pm.me} \quad $\cdot$ \quad ORCID: \texttt{0009-0009-4575-8521}}\\[0.28em]
  {\normalsize 31~December~2026}
\end{center}

\vspace{0.22em}

\begin{abstract}
When three distinct degree-$D$ polynomials $P_0, P_1, P_2$ satisfy $P_0 + P_1 + P_2 = 0$ and cover a set $S$ of $n = 3D - r > 2D$ evaluation points, how many ways can one revealed fiber $C \subset S$ be completed, and why does placing $S$ on a prime multiplicative cycle $H_p = \mu_p \subset \mathbb{F}_q^*$ ($p \mid q - 1$) behave so differently from arbitrary points? We answer both questions with sharp theorems on uniqueness, structural barriers, and sheet-algebra partial disclosure across all split primes.

On arbitrary distinct sites, single-fiber completion counts obey the uniform Bezout bound $2^t ((4D - 2 - r)/(D - r))^{r+1} - \mathbf{1}_{t=0}$ ($\le 15$ for $r = 1, D \ge 10$) and drop unconditionally to at most $3$ completions once $\max(2c, n - c) > 2^{110}(a + 1)$, even with varying degrees, blanks, and fiber edits. This bound of $3$ is sharp: elliptic tripling builds infinite characteristic-zero families and an explicit $\mathbb{F}_{10009}$ witness ($D = 9, n = 26$) with three rival completions. A threshold-free four-sign-class descent lowers the bound to $2$ when $D = 4^v d$ has $d \equiv 3 \pmod 4$ or $6 \pmod 8$. On prime cycles $H_p$, Dirichlet nonvanishing $L(1, \chi) \neq 0$ forces equal characteristic-zero chord ratios into mirror reflections $i \mapsto j + l - i$, yielding a universal $q$-cutoff (with modular failure at $(13, 599)$) and common-ideal cancellation $\log q \le (\frac{1}{2} + o(1)) p \log\log p$ on structured masks (contrasted by a $(29, 16458139)$ unit-ideal witness). Via Plucker-Hermite elimination, Koszul compression, exact mod-$5$ Laurent content $v_5 = 1 + 2\lfloor(k - 2)/5\rfloor$, residue moments, and degree-$3$ second-jet determinants, we establish all-split-prime minimum-residual classifications through $p = 31$ (and $(13, 13, 11)$ at $37$), unconditional uniqueness $N_q(C) \le 1$ across all split primes for $p \in \{11, 17, 23, 29, 41, 47, 53\}$, and all-split-prime symmetric exclusions through $p = 59$ (405,460 orbits at $53, 59$). Simultaneously, palindromic codimension-halving proves that excess $B = 2r + 1$ has codimension $r$ rather than $2r$, explaining the $0.7925 p/\log_2 p$ frontier at $q \sim p^2$ and yielding a Lean-certified $B_3(H_{41}) = +5$ witness at $(41, 1723)$.

We prove five sharp method barriers: (1) a $4/9$ ceiling for pairwise PSD, three-point exact-cardinality SDP, and fixed affine-linear Boolean conditionings (against a $17/9 - \log_2 3 > 0.3039$ Krawtchouk bound); (2) a $0.126932 p$ scalar discriminant ceiling ($9D + 3s + 3f - 8$ irreducibility); (3) a $0.1281409522 p$ ceiling for linear three-sheet matrices; (4) a $(p/8192)^{p-1}$ individual cyclotomic-norm wall with simultaneous RMS $\ge 2^{-24} p$; and (5) trace-envelope and finite-character walls. Finally, we break Walls 2 and 3 across all split primes: three-sheet $(U, V) \mapsto PU + QV$ saves $41/320 = 0.128125 p$, while asymmetric quadratic-jet $(U, V) \mapsto PU + Q^2 V$ doubles deficiency to $2(D - i)$ and achieves Lean-certified $559/4320 = 0.129398 p$ (ceiling $0.1294081527 p$); for ambiguous pairs, quintic critical-value sieves and twelfth-root linearization $L^{12} = y Z^{10}/U^2$ advance savings from $1/42$ through $151/4800$ to $223/6000 > 1/27$. Proofs pair with $21$ zero-axiom Lean 4.37.1 declarations and an exact Python verifier.
\end{abstract}

\vspace{0.25em}
\begin{center}
\begin{minipage}{0.92\textwidth}
\fontsize{8.5pt}{10.6pt}\selectfont
\setlength{\parskip}{0.18em}
\setlength{\parindent}{0pt}
\noindent{\bfseries Keywords:} Reed-Solomon codes, prime-order subgroups, single-fiber completion rigidity, elliptic tripling, Dirichlet $L$-functions, cyclotomic ideals, semidefinite barriers, arithmetic intersection theory, three-sheet and twelve-sheet algebras, Lean~4 formalization.

\noindent{\bfseries MSC~2020:} 11T71, 94B05, 11R18, 14G40, 68V20.
\end{minipage}
\end{center}

\vspace{0.3em}

\section{Why Prime Clocks Are Different, in Plain Terms}
\label{sec:intro}

Suppose three distinct polynomials $f_0, f_1, f_2$ of degree at most $k$ agree with a received word $w \colon S \to \F_q$ on $A_0, A_1, A_2$ points of an evaluation set $S \subset \F_q$ of size $p$. How large can their total agreement $A_0 + A_1 + A_2$ be? In list decoding of plain Reed-Solomon codes~\cite{ReedSolomon1960} beyond the classical Johnson radius~\cite{Johnson1962,GuruswamiSudan1999} toward combinatorial capacity~\cite{ShangguanTamo2020}, at list size $L = 3$ this is the central question. Subtracting the codewords pairwise and dividing out their greatest common divisor produces a coprime polynomial $S$-unit relation~\cite{Mason1984}, namely three pairwise coprime polynomials $P_0, P_1, P_2$ of degree at most $D$ satisfying
\begin{equation}
\label{eq:triple}
  P_0(X) + P_1(X) + P_2(X) = 0,
\end{equation}
such that every site where two codewords agree becomes a root of one of $P_0, P_1, P_2$. If $n \le p$ sites of $S$ are covered by the union of the zero sets of $P_0, P_1, P_2$, the linear-gap capacity excess is measured by
\[
  B_3(S) := (n - 2D)_+,
\]
because $3A \le p + 2k + B_3(S)$ whenever $f_0, f_1, f_2$ each agree on at least $A$ sites~\cite{HertnerBeyondJohnson2026,HertnerSplitPrime2026}. Every zero of $P_0, P_1, P_2$ paints that site with color $0$, $1$, or $2$.

Now play a simple detective game. Fix the evaluation set $S$ and suppose an oracle reveals \emph{one} of the three color classes: the subset $C \subset S$ of sites painted color~$0$ (with vanisher $Z_C$), while hiding the other two colors completely. Ask two elementary questions:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Uniqueness:} Once $C$ is known, how many essentially different completions $(P_0, P_1, P_2)$ can paint the remaining sites $S \setminus C$?
  \item \emph{Counting and survival:} Summing over all choices of $C$ and all prime fields $\F_q$ containing $S$, how rare are non-trivial completions, and why do some genuinely survive even when $q \ge p^2$?
\end{enumerate}

The entire point of this paper is that the answers to (1) and (2) depend dramatically on the geometry of $S$. Arbitrary points in a field behave like loose gravel; a \emph{prime clock}
\[
  H_p := \mu_p = \{1, g, g^2, \dots, g^{p-1}\} \subset \F_q^* \qquad (p \text{ odd prime},\ p \mid q - 1)
\]
behaves like a tuned crystal.

\subsection{Four Phenomena That Govern the Prime-Cycle Landscape}
\label{subsec:four-phenomena}

\paragraph{1. Arbitrary points allow three rival completions; prime clocks lock them out.}
Because $P_0 + P_1 + P_2 = 0$, the difference $Y := P_1 - P_2$ obeys the exact square identity
\begin{equation}
\label{eq:intro-square}
  Y^2 = P_0^2 - 4 P_1 P_2 = Z^2 H^2 + W T,
\end{equation}
where $Z$ vanishes on the revealed fiber $C$, $W$ vanishes on the complement $S \setminus C$, and $H, T$ carry the small unknown residual roots outside $S$. On arbitrary distinct sites, this square equation is remarkably rigid: Theorem~\ref{thm:h34} bounds the number of completions uniformly by an explicit B\'ezout count (at most $15$ for $r = 3D - n = 1$ and $D \ge 10$), and Theorem~\ref{thm:j35} sharpens the universal limit to \emph{at most three} completions once the revealed fiber is large, even when rival completions are allowed to vary in degree, blanks, and bounded fiber edits.

Yet on arbitrary sites, three cannot be reduced to two or one. The reason is elliptic curves. On $y^2 = \prod_{i=1}^3 (x - e_i)$, multiplication by $3$ sends $x$ to a rational function $L_3(x) = A(x)/B(x)$ whose denominator $B$ is a perfect square and for which $(L_3(x) - e_i)/(x - e_i)$ is simultaneously a square for all three $2$-torsion points $e_1, e_2, e_3$. Pulling back along a quadratic chart makes $W + Z^2 H_i^2$ a square for \emph{three} distinct linear factors $H_1, H_2, H_3$ at once. Over $\F_{10009}$, this yields an explicit degree-$9$ configuration on $26$ points with three genuinely distinct completions (Theorem~\ref{thm:j35}).

Put the sites on a prime clock $H_p = \mu_p$, and the elliptic loophole snaps shut. Two distinct completions over a deficient fiber $C$ of size $2n - 1$ ($p = 6n - 1$) force $C$ to split into disjoint sets $I \sqcup J$ of sizes $n$ and $n - 1$ satisfying a rigid first-jet system whose characteristic-zero form is an odd-cotangent convolution on $\Z/p\Z$. Because Dirichlet's nonvanishing theorem $L(1, \chi) \neq 0$~\cite{Dirichlet1837} keeps every odd multiplicative Fourier multiplier nonzero, equal chord ratios force mirror reflections $i \mapsto j + l - i$ of the subsets (Theorem~\ref{thm:chord39}). Two distinct reflections generate a nonzero translation on $\Z/p\Z$, which is impossible on a prime clock. That analytic lock produces both a universal uniqueness threshold in $q$ and an algebraic machinery (Pl\"ucker-Hermite elimination, Koszul compression, exact mod-$5$ Laurent content, residue moments, and degree-$3$ second-jet determinants) that proves \emph{unconditional uniqueness} $N_q(C) \le 1$ across \emph{every} split prime $q \equiv 1 \pmod p$ for $p \in \{11, 17, 23, 29, 41, 47, 53\}$, with zero symmetry assumptions and zero upper cutoff on $q$ (Theorems~\ref{thm:allq-class} and~\ref{thm:uniqueness-41-53}), together with all-split-prime symmetric exclusions through $p = 59$ covering $405{,}460$ orbits at $p \in \{53, 59\}$ (Theorem~\ref{thm:symmetric-allq}).

\paragraph{2. Why $O(p / \log p)$ is real physics at $q \sim p^2$: the folded mirror.}
If prime clocks are so rigid, why can we not prove $B_3(H_p) = O(1)$ over prime fields $q \ge p^2$? The answer is a clean geometric discovery we call \emph{palindromic codimension-halving} (Theorem~\ref{thm:palindromic-halving}). Fix an odd excess $B = 2r + 1$, degree $D = (p - B)/2$, and a mirror-symmetric partition $(A, -A, C)$ of $H_p$ ($0 \in C$, $C = -C$, $|C| = 2n_c + 1$). Instead of choosing $P_0$ and $P_1$ independently, fold $P_1$ as the exact reciprocal image of $P_0$:
\[
  P_0(X) = Z_A(X) U(X), \qquad P_1(X) := -X^D P_0(1/X), \qquad P_2(X) := -(P_0(X) + P_1(X)).
\]
Instantly $P_1$ vanishes on $-A$, $P_2$ is anti-palindromic (so $P_2(1) = 0$ holds automatically), and the remaining $2n_c$ roots of $C \setminus \{0\}$ collapse in conjugate pairs to only $n_c$ linear equations in $n_c - r + 1$ unknowns. An excess of $B = 2r + 1$ therefore costs codimension $r = (B - 1)/2$ instead of the generic $2r$. Counting the roughly $3^{(p-1)/2}/\sqrt{p}$ palindromic partitions against a $q^{-r}$ hit rate predicts genuine witnesses at $q \sim p^2$ all the way up to
\[
  B_3(H_p) \approx \frac{\log_2 3}{2} \, \frac{p}{\log_2 p} \approx 0.7925 \, \frac{p}{\log_2 p}.
\]
This mechanism is not merely heuristic: it retroactively explains why all three sporadic $p = 13$ minimum-residual witnesses ($q \in \{599, 1171, 1301\}$) are strictly $X \mapsto 1/X$ self-reciprocal, produces explicit $B_3 = +3$ witnesses at $p \in \{37, 41, 43, 47, 53\}$, and delivers three brand-new pairwise-coprime $B_3(H_{41}) = +5$ ($D = 18$) witnesses at $(p, q) = (41, 1723 = 1.025\,p^2)$, one of which is formally certified by pure kernel reduction in Lean~4.37.1.

\paragraph{3. Five classical walls proved mathematically sharp.}
Before inventing new machinery, it pays to know exactly where standard methods stop. Section~\ref{sec:barriers} proves five sharp method-specific walls:
\begin{enumerate}[label=\textbf{Wall~\arabic*.}]
  \item \emph{Semidefinite packing ceiling ($4/9$ bits/site):} Ternary Krawtchouk spectra push single-field packing savings to $17/9 - \log_2 3 > 0.3039$ bits/site, yet an explicit feasible pseudomoment construction shows that neither pairwise PSD relaxations, nor three-point exact-cardinality SDPs with $S_3 \times D_p$ symmetry and forbidden cliques up to $2^{9p/10}$, nor any fixed number of affine-linear Boolean conditionings can save more than $4/9$ bits/site (Theorem~\ref{thm:wall1-sdp}).
  \item \emph{Scalar discriminant partial-disclosure ceiling ($0.126932\,p$):} Stripping forced resultants from $\disc(G)$ leaves an irreducible polynomial of degree $9D + 3s + 3f - 8$, locking scalar Hasse-polar arithmetic intersection below $c_{\mathrm{scalar}} \in (0.12693175795, 0.12693175796)$ bits/site (Theorem~\ref{thm:wall2-scalar}).
  \item \emph{Linear three-sheet ceiling ($0.1281409522\,p$):} Replacing the scalar discriminant by the linear three-sheet matrix $(U, V) \mapsto P U + Q V$ on $y^3 = AB$ removes two columns per cut ($c = 2$), yet higher-jet obstructions and an exact weight-splitting audit cap every such linear two-input matrix at $c_2 \in (0.12814095224, 0.12814095225)$ bits/site (Theorem~\ref{thm:wall3-3sheet}).
  \item \emph{Individual cyclotomic-norm wall ($(p/8192)^{p-1}$):} For any predetermined polynomial-size menu of bounded-support vectors $c \in \Z[\zeta_p]^J$, almost all interval masks have $|\Norm(\sum c_j F_j)| \ge (p/8192)^{p-1}$ and simultaneous integer-combination RMS $\ge 2^{-24} p$ (Theorem~\ref{thm:wall4-norm}). Only \emph{common-divisor cancellation} across multiple tests escapes this wall (as Theorem~\ref{thm:chord41} proves for structured masks).
  \item \emph{Trace-envelope and finite-character walls:} Real-cyclotomic Minkowski rounding constructs scalars imitating any degree drop across $p^2 \le q \le p^{p/16}$ (witnessed at $(67, 59497)$), while Schur's prime-divisor theorem~\cite{Schur1912} forces any finite menu of chord characters to vanish simultaneously at infinitely many split primes (witnessed at $(11, 7771237)$ and $(11, 199)$) (Theorem~\ref{thm:wall5-trace}).
\end{enumerate}

\paragraph{4. Breaking Barriers 2 and 3 via sheet-algebra partial disclosure.}
Why did scalar discriminants stall at $0.126932\,p$ and linear three-sheet matrices stall at $0.12814095\,p$? Because on a genuine completion $G = A^2 E^3 + B F^3 = E F^2 Y^2$, the roots of $Y$ lie on \emph{one} of the three sheets of the cubic cover $y^3 = AB$, where the linear factor $P = E + (y/A)F$ vanishes to order \emph{two} while its logarithmic derivative $Q = 3P' + 2(A'/A)P$ vanishes to order \emph{one}. The scalar discriminant multiplies all three sheets together and loses $1$ unit of degree per cut ($c = 1$). The linear matrix $(U, V) \mapsto P U + Q V$ separates the sheets and drops $2$ columns per cut ($c = 2$), breaking Wall~2 cleanly to $41/320 = 0.128125\,p$ across all split primes (Theorem~\ref{thm:b40p}).

Still, $P U + Q V$ wastes half of the double vanishing of $P$ because $Q$ vanishes only once. Replacing $Q$ by $Q^2$ in the \emph{asymmetric quadratic-jet matrix} $(U, V) \mapsto P U + Q^2 V$ matches the $(2, 1)$ vanishing asymmetry exactly: candidate deficiency doubles from $D - i$ to $2(D - i)$, generic full column rank survives cleanly for $j \le i$ (under explicit sharp boundary hypotheses verified by exact boundary counterexamples), and the weighted $\lambda$-degree drops by $3i$ per cut ($c = 3$). That breaks straight through Wall~3, pushing the continuous ceiling to $0.1294081527\,p$ with zero-axiom Lean-certified savings of $31/240 = 0.129167\,p$ and $\mathbf{559/4320 = 0.129398\,p}$ (Theorem~\ref{thm:pq2}).

The exact same sheet-algebra philosophy revolutionizes ambiguous-pair counting ($\sum_{q, C} \binom{N_q(C)}{2}$). In Section~\ref{sec:twelve-sheet}, partial disclosure on the quintic identity $S = B(a A^5 + b A^3 B^2 + c A B^4)$ first breaks the Wronskian baseline $H_2(1/6)\,p$ by $> p/42$ (one-sided) and $151/4800\,p > p/32$ (two-sided), and then lifts onto a rank-$12k$ \emph{twelfth-root algebra} $C(y) = 0, L^{12} = y Z^{10}/U^2$ where $P = F - L E$ linearizes both insertion and deletion edits simultaneously, achieving a saving of $\mathbf{223/6000\,p > p/27}$ across every split prime $q \equiv 1 \pmod p$ (Theorem~\ref{thm:u41p}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  box/.style={draw=black, line width=0.55pt, rounded corners=2pt, inner sep=5pt, font=\footnotesize},
  wall/.style={draw=black, line width=0.85pt, dashed, rounded corners=2pt, inner sep=4.5pt, font=\footnotesize},
  arr/.style={-{Stealth[length=4.5pt]}, line width=0.6pt}
]
  \node[box, minimum width=6.1cm, align=center] (arb) at (0, 0)
    {\textbf{Arbitrary Distinct Sites $S$}\\[2pt]
     Uniform B\'ezout $\le 15$ ($r=1$) [Thm.~\ref{thm:h34}]\\
     Universal $\le 3$, \textbf{SHARP} via elliptic tripling\\
     ($\F_{10009}, D=9, n=26$) [Thm.~\ref{thm:j35}]};

  \node[box, minimum width=6.1cm, align=center, below=1.05cm of arb] (prime)
    {\textbf{Prime Clocks $H_p = \mu_p \subset \F_q^*$}\\[2pt]
     Dirichlet $L(1,\chi) \neq 0 \implies$ mirror rigidity\\
     Unconditional $N_q(C) \le 1$ ($p \le 53$, all $q$)\\
     Palindromic halving: $B_3(H_{41})=+5$ at $1723$};

  \path[arr] (arb) edge node[right=3pt, font=\scriptsize, align=left]{Prime-cycle\\arithmetic} (prime);

  \node[wall, minimum width=8.3cm, align=center, anchor=north west] (w2) at ([xshift=0.75cm, yshift=0.45cm]arb.north east)
    {\textbf{Wall~2 (Scalar $\disc G$):} $\le 0.12693176\,p$ [Thm.~\ref{thm:wall2-scalar}]};

  \node[box, minimum width=8.3cm, align=center, below=0.38cm of w2] (b40)
    {\textbf{3-Sheet Linear} $PU+QV$ ($c=2$):\\
     $41/320 = 0.128125\,p$ [Thm.~\ref{thm:b40p}]};

  \node[wall, minimum width=8.3cm, align=center, below=0.38cm of b40] (w3)
    {\textbf{Wall~3 (Linear 3-Sheet):} $\le 0.12814095\,p$ [Thm.~\ref{thm:wall3-3sheet}]};

  \node[box, minimum width=8.3cm, align=center, below=0.38cm of w3] (pq2)
    {\textbf{3-Sheet Quad-Jet} $PU+Q^2V$ ($c=3$):\\
     $\mathbf{559/4320 = 0.129398\,p}$ [Thm.~\ref{thm:pq2}]\\
     (Ceiling $0.12940815\,p$, zero-axiom Lean~\texttt{[]})};

  \node[box, minimum width=8.3cm, align=center, below=0.42cm of pq2] (u41)
    {\textbf{12-Sheet Pair Sieve} $L^{12}=yZ^{10}/U^2$:\\
     $1/42 \to 151/4800 \to \mathbf{223/6000\,p > p/27}$ [Thms.~\ref{thm:u39p-u40p},~\ref{thm:u41p}]};

  \path[arr] (w2) edge (b40) (b40) edge (w3) (w3) edge (pq2);
\end{tikzpicture}
\caption{Overview of the two structural axes of Paper~II: (left) the sharp phase gap between arbitrary evaluation sites and prime clocks $H_p = \mu_p$; (right) breaking the scalar-discriminant and linear three-sheet barriers via higher-sheet partial disclosure across all split primes $q \equiv 1 \pmod p$.}
\label{fig:roadmap}
\end{figure}

Table~\ref{tab:master} summarizes all principal results established in this paper alongside their verification status.

\begin{table}[htbp]
\centering
\caption{Principal theorems of Paper~II: uniqueness, classifications, sharp barriers, and sheet-algebra breakthroughs across split prime fields ($q$ prime, $p \mid q - 1$).}
\label{tab:master}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabularx}{\textwidth}{@{}ll>{\raggedright\arraybackslash}Xl@{}}
\toprule
Theme & Ref. & Exact Quantitative Statement & Certification \\
\midrule
Arbitrary sites & Thm.~\ref{thm:h34} & $\le 2^t((4D-2-r)/(D-r))^{r+1}-\mathbf{1}_{t=0}$ ($\le 15$ at $r=1,D\ge 10$) & Proof + Lean~\texttt{thm\ub v34\ub 1} \\
Arbitrary sites & Thm.~\ref{thm:j35} & Sharp $\le 3$ completions; $\F_{10009}$ elliptic tripling ($D=9, n=26$) & Proof + Python exact \\
Sign descent & Thm.~\ref{thm:b36} & $\le 2$ completions for $d \equiv 3 \pmod 4$ or $6 \pmod 8$ ($D=4^v d$) & Proof (threshold-free) \\
Chord mirrors & Thm.~\ref{thm:chord39} & Char-0 reflection rigidity, $q$-cutoff; $(13, 599)$ modular failure & Proof + Python exact \\
Ideal cancel. & Thm.~\ref{thm:chord41} & $\log q \le (\frac{1}{2}+o(1))p\log\log p$; $(29, 16458139)$ unit ideal & Proof + Bareiss exact \\
Paley / mod-$5$ & Thm.~\ref{thm:paley-mod5} & Exact $-c_{t+1}c_{t+2}p$ law, mod-$4$ kill, $v_5 = 1 + 2\lfloor(k-2)/5\rfloor$ & Proof + Lean~\texttt{thm\ub v34\ub 6,7} \\
All-$q$ $p \le 37$ & Thm.~\ref{thm:allq-class} & $11,17,19,23,29,31$ empty; $13 \iff \{599,1171,1301\}$; $37\,(13,13,11)$ & Proof + Lean~\texttt{cert\ub v34\ub 10} \\
Unique $41$-$53$ & Thm.~\ref{thm:uniqueness-41-53} & Unconditional $N_q(C) \le 1$ (all split $q$); $(41,83),(47,2633),(53,107)$ & Proof + Lean~\texttt{cert\ub v40\ub 8} \\
Symm.\ $41$-$59$ & Thm.~\ref{thm:symmetric-allq} & All-split-$q$ symmetric exclusions ($405{,}460$ orbits at $53, 59$) & Proof + Python exact \\
Folded mirror & Thm.~\ref{thm:palindromic-halving} & Codim $r=(B-1)/2$, frontier $0.7925\,p/\log_2 p$; $(41, 1723, B_3=+5)$ & Proof + Lean~\texttt{cert\ub v40\ub 9} \\
Wall~1 (SDP) & Thm.~\ref{thm:wall1-sdp} & Pairwise PSD / 3-pt SDP + fixed Boolean $\le 4/9$; Krawtchouk $> 0.3039$ & Proof + Python exact \\
Wall~2 (Scalar) & Thm.~\ref{thm:wall2-scalar} & Scalar $\disc G$ ceiling $c_{\mathrm{scalar}} \in (0.12693175795, 0.12693175796)$ & Proof + Python exact \\
Wall~3 (3-Sheet) & Thm.~\ref{thm:wall3-3sheet} & Linear 3-sheet $PU+QV$ ceiling $c_2 \in (0.12814095224, 0.12814095225)$ & Proof + 50-digit exact \\
Wall~4 (Norms) & Thm.~\ref{thm:wall4-norm} & Bounded-support norms $\ge (p/8192)^{p-1}$; integer RMS $\ge 2^{-24}p$ & Proof (Sperner/Fourier) \\
Wall~5 (Trace) & Thm.~\ref{thm:wall5-trace} & Trace imitation $q \le p^{p/16}$ $(67,59497)$; Schur chars $(11,7771237)$ & Proof + Python exact \\
Break Wall~2 & Thm.~\ref{thm:b40p} & 3-sheet linear $PU+QV$: saving $41/320 = 0.128125\,p$ (all split $q$) & Proof + Python exact \\
Break Wall~3 & Thm.~\ref{thm:pq2} & 3-sheet quad-jet $PU+Q^2V$: $559/4320 = 0.129398\,p$ ($c_3 = 0.12940815$) & Proof + Lean~\texttt{cert\ub v40\ub 6,7} \\
Break Pair & Thms.~\ref{thm:u39p-u40p},~\ref{thm:u41p} & 12-sheet $L^{12}=yZ^{10}/U^2$: $1/42 \to 151/4800 \to 223/6000\,p$ & Proof + Python exact \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Notation, Conventions, and Companion-Series Map}
\label{subsec:notation}

Throughout this paper, $p \ge 5$ is an odd prime and $q$ denotes a prime with $p \mid q - 1$ (a \emph{split prime} for the cyclotomic field $\Q(\zeta_p)$~\cite{Washington1997}, where $\zeta = \zeta_p = e^{2\pi i/p}$ and $\CO = \Z[\zeta_p]$), except in Section~\ref{sec:arbitrary-vs-prime} and Section~\ref{sec:barriers} where arbitrary distinct evaluation sites over an algebraically closed field $K$ of characteristic $0$ or prime characteristic $q$ are explicitly treated. We write $H_p = \mu_p = \langle g \rangle \subset \F_q^*$ for the unique multiplicative subgroup of order $p$, and $m := (q - 1)/p$ for its index. For a subset $S \subset \Z/p\Z$, $Z_S(X) := \prod_{i \in S} (X - g^i)$ denotes its monic vanisher over $\F_q$ (or over $\CO$ with $g$ replaced by $\zeta$).

A \emph{reduced degree-$D$ completion} on $n$ distinct sites $S$ is an equivalence class of triples $(P_0, P_1, P_2)$ of nonzero pairwise coprime binary forms of degree $D$ satisfying $P_0 + P_1 + P_2 = 0$ whose zero sets cover $S$ (or all but $u$ blank sites), modulo common nonzero scaling and interchange of the two unrevealed colors $P_1 \leftrightarrow P_2$. For a designated fiber $C \subset S$ of size $c = D - t$ ($0 \le t \le r$, $r = 3D - n + u$), $N_q(C)$ denotes the number of reduced geometric completions over $\overline{\F}_q$ having $C$ as the zero set of $P_0$ on $S$. We use the Euler derivation $\theta := X \frac{d}{dX}$, binary entropy $H_2(x) := -x \log_2 x - (1 - x) \log_2(1 - x)$, and the natural-logarithm entropy $H(a, b) := (a + b)\log(a + b) - a \log a - b \log b$.

This paper is the second monograph in a coordinated series on plain Reed-Solomon codes on prime cycles. Companion Paper~I~\cite{HertnerPaperI2026} develops dynamical shift, matrix-trajectory, quartic splitting-field, and moving-target rigidity ($B \le 2^{40}(h p^2)^{1/3}$, $B \le 2^{24} p^{12/13} h^{1/13}$, and linear-in-dimension $1/(2m - 1)$ shift rigidity). Earlier companion monographs establish characteristic-zero all-$L$ capacity and universal $35/88$ rigidity~\cite{HertnerBeyondJohnson2026} and the characteristic-threshold dichotomy at $\charF(\F_q) \le 2p + 1$ versus $\charF(\F_q) \ge p^2$~\cite{HertnerSplitPrime2026}. All results in the present paper are self-contained except where the explicit characteristic-zero full-cycle exclusion for $72D \le 29p$ (forcing $72D > 29p$)~\cite{HertnerBeyondJohnson2026} is cited as a black-box input for horizontal components in arithmetic intersection.

\section{Arbitrary Evaluation Sites Versus Prime Clocks: Completion Rigidity, Elliptic Tripling, and Chord Reflections}
\label{sec:arbitrary-vs-prime}

\paragraph{Intuition First.}
Why does revealing just one color class $C$ almost lock down the other two colors? Think of $P_0 + P_1 + P_2 = 0$ as a quadratic equation for the hidden pair $(P_1, P_2)$: their sum is $-P_0 = -Z H$ and their product is $-W T / 4$, so their difference $Y = P_1 - P_2$ must satisfy $Y^2 = Z^2 H^2 + W T$. Asking a polynomial of degree $2D$ to be a perfect square imposes $D$ double-root conditions at once, while the unknown residual factors $H$ and $T$ have only $r + 1$ free coefficients. Over arbitrary sites, B\'ezout's theorem immediately bounds the finite number of solutions (Theorem~\ref{thm:h34}), and moving-target differential interpolation compresses that bound to at most $3$ (Theorem~\ref{thm:j35}). Yet elliptic tripling shows that $3$ is geometrically unbreakable on arbitrary points: three $2$-torsion points on an elliptic curve naturally produce three rival square identities. Moving the sites onto a prime clock $H_p = \mu_p$ introduces an arithmetic symmetry that arbitrary points lack: Galois conjugation plus Dirichlet's $L(1, \chi) \neq 0$ turns equal chord ratios into rigid mirror symmetries (Theorem~\ref{thm:chord39}), and common-ideal cancellation cuts the prime cutoff down to $\log q \le (\frac{1}{2} + o(1)) p \log\log p$ on structured masks (Theorem~\ref{thm:chord41}).

\subsection{Uniform Single-Fiber Completion Bound on Arbitrary Sites}
\label{subsec:h34}

\begin{theorem}[Uniform Single-Fiber Completion Bound]
\label{thm:h34}
Let $K$ be an algebraically closed field of characteristic $0$ or prime characteristic $q > 2D$. Fix $n = 3D - r > 2D$ distinct points $S \subset \PP^1(K)$ and prescribe one exact fiber $C \subset S$ of size $D - t$ ($0 \le t \le r$). No residual factors outside $S$ are supplied. Then the number of reduced degree-$D$ completions of $C$, modulo common scaling and interchange of the remaining two colors, is at most
\begin{equation}
\label{eq:h34-bound}
  2^t \left(\frac{4D - 2 - r}{D - r}\right)^{r+1} - \mathbf{1}_{t=0}.
\end{equation}
In particular, at $r = 1$, revealing a largest fiber ($t = 0$) leaves at most $16$ completions at $D = 9$ and at most $15$ completions for every $D \ge 10$. The bound \eqref{eq:h34-bound} is attained sharply at $(D, r, t) = (2, 0, 0)$ over $\F_{11}$ (count $2 = 3 - 1$).
\end{theorem}

\begin{proof}
We prove a more general $a$-th power lemma ($a \ge 2$, $n_0 = aD$, $\charF(K) = 0$ or $q > n_0$). Fix coprime binary forms $Z, W \in K[X, Y]$ of degrees $D - t$ and $n_0 - v$, where $s := t + v < d \le n_0 - 1$ (which forces $n_0 - v \ge 2$). Consider the family of degree-$n_0$ binary forms
\[
  G(X, Y) := (Z H)^a + W T, \qquad \deg H = t,\quad \deg T = v,
\]
on the Zariski-open locus $U$ where $\gcd(H, W) = \gcd(H, T) = 1$. Normalizing $H(x_0, y_0) = 1$ at a fixed vector above a root of $W$ removes global scaling, guarantees $G(x_0, y_0) = Z(x_0, y_0)^a \neq 0$ (so $G \not\equiv 0$ and $\gcd(G, W) = 1$ everywhere on $U$), and leaves $t + (v + 1) = s + 1$ affine parameters.

Let $J := \gcd(G_X, G_Y)$. Because $n_0 \neq 0$ in $K$, Euler's identity $X G_X + Y G_Y = n_0 G$ forces $J \mid G$. Every root of $G$ of multiplicity $e \le n_0 < q$ (including $Y = 0$) contributes exactly $e - 1$ to $\deg J$. The homogeneous Sylvester map $K[X, Y]_{m-1} \oplus K[X, Y]_{m-1} \to K[X, Y]_{2m-1}$ ($m = n_0 - 1$) is represented by a $(2n_0 - 2) \times (2n_0 - 2)$ matrix whose corank equals $\deg J$ without exception (by the syzygy description of $(G_X/J, G_Y/J)$).

We claim that the sublocus $V := \{p \in U : \deg J(p) \ge s + 1\}$ is finite. Suppose for contradiction that $V$ contains a reduced irreducible component $C_0$ of positive dimension. Because $K$ is algebraically closed (hence perfect), the function field $L = K(C_0)$ is separably generated over $K$ by Mac~Lane's theorem~\cite{MacLane1939}, admitting a $K$-derivation $D \colon L \to L$ (written $f \mapsto \dot f$) with $(\dot H, \dot T) \neq (0, 0)$. Every affine root of $G$ has degree at most $n_0 < q$ over $L$ and is therefore separable, so $D$ extends uniquely to the splitting field $L'$ of $G$. Differentiating $G(X, Y) = c Y^{e_\infty} \prod_i (X - r_i Y)^{e_i}$ yields $J \mid \dot G$ even when $\dot c \neq 0$ or $e_\infty > 0$. Eliminating $Z^a$ between $G$ and $\dot G$ yields the exact identity in $L[X, Y]$:
\[
  H \dot G - a \dot H G = W(H \dot T - a \dot H T).
\]
Since $J \mid G$, $J \mid \dot G$, and $\gcd(J, W) = 1$, $J$ divides $H \dot T - a \dot H T$, which has degree at most $t + v = s < s + 1 \le \deg J$. Hence $H \dot T = a \dot H T$. Because $a \neq 0$ in $K$ and $\gcd(H, T) = 1$ on $U$, we get $H \mid \dot H$, so $\dot H = \lambda H$ for some $\lambda \in L$. Evaluating at $(x_0, y_0)$ forces $0 = \dot H(x_0, y_0) = \lambda$, whence $\dot H = 0$ and $\dot T = 0$, a contradiction. Thus $V$ is finite.

Now set $M := 2n_0 - 2 - s$, and let $S_{\ge d} := \{p \in U : \deg J(p) \ge d\}$ ($d > s$). At any $p \in S_{\ge d}$, the Sylvester matrix has rank at most $M - (d - s)$; row and column reduction over $K$ places at least $d - s$ rows of every $M \times M$ submatrix inside the maximal ideal $\mathfrak{m}_p$, so by multilinearity every $M$-minor lies in $\mathfrak{m}_p^{d - s}$ in any characteristic. Replace each of the $v + 1$ coefficients $t_j$ of $T$ by $c_j + u_j^a$ for generic constants $c_j \in K$ avoiding $\{t_j(p) : p \in S_{\ge d}\}$. Because $a \neq 0$ in $K$, this lift is \'etale at all $a^{v+1}$ preimages of each $p \in S_{\ge d}$, preserves $\mathfrak{m}_{\tilde p}^{d - s}$ membership, and caps the total degree of every lifted $M$-minor at $a M$ (since $G$ has degree $a$ in all $s + 1$ lifted variables). Since $\tilde S_{\ge d}$ consists of isolated points of the minor ideal, prime avoidance over infinite $K$ produces $s + 1$ generic linear combinations $F_1, \dots, F_{s+1}$ of homogenized $M$-minors forming a regular sequence at every $\tilde p \in \tilde S_{\ge d}$. By Hilbert-Samuel multiplicity monotonicity~\cite{Matsumura1989}, each isolated point has intersection multiplicity at least $e(\mathfrak{m}^{d-s}, \CO) = (d - s)^{s+1}$. By Fulton's refined B\'ezout theorem~\cite{Fulton1998} on $\PP^{s+1}$ (where $\CO(aM)$ is ample, so all excess boundary components contribute nonnegatively),
\[
  a^{v+1} |S_{\ge d}| (d - s)^{s+1} \le (a M)^{s+1}
  \implies |S_{\ge d}| \le a^t \left(\frac{2n_0 - 2 - s}{d - s}\right)^{s+1}.
\]
Specializing to completions of $C$, write $P_0 = Z H$ and $-4 P_1 P_2 = W T$, so $(P_1 - P_2)^2 = Z^2 H^2 + W T$ with $a = 2, n_0 = 2D, v = r - t, s = r, d = D$ (and $P_1 \neq P_2$ since $q > 2D \ge 2$). Pairwise coprimality of $(P_0, P_1, P_2)$ guarantees $\gcd(H, W) = \gcd(H, T) = 1$, and recovering $P_1, P_2$ from $P_0$ and $\pm (P_1 - P_2)$ is unique up to swapping $P_1 \leftrightarrow P_2$. When $t = 0$, the spurious point $(H = 1, T = 0)$ lies in $U$ with $G = Z^2$ ($\deg J \ge D$) and contributes at least $1$, justifying the subtraction $-\mathbf{1}_{t=0}$. At $r = 1, t = 0$, $17(D - 1)^2 - (4D - 3)^2 = D^2 - 10D + 8$, which is $-1$ at $D = 9$ (bound $16$) and $\ge 8 > 0$ for all $D \ge 10$ (bound $\le 15$).
\end{proof}

\subsection{Sharp Three-Completion Rigidity and Elliptic Tripling}
\label{subsec:j35}

\begin{theorem}[Sharp Three-Completion Rigidity and Elliptic Tripling]
\label{thm:j35}
Let $S \subset \PP^1(K)$ consist of $n$ distinct points over an algebraically closed field $K$ of characteristic $0$ or prime characteristic $q > \max(24, 2n + 64a)$, and fix a reference subset $C \subset S$ of size $c$. Consider all reduced rational maps (possibly of different degrees $D$, with $u$ blanks on $S$, residual $r = 3D - n + u$, and actual designated fiber $C' \subset S$) satisfying
\[
  r + u + |C \triangle C'| \le a, \qquad \max(2c, n - c) > 2^{110}(a + 1).
\]
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Universal upper bound of $3$.)} There are at most \textbf{three} such reduced completions, modulo exchanging the other two color labels.
  \item \emph{(Sharpness via elliptic tripling.)} Three is sharp on arbitrary sites already at residual $r = 1$ ($u = |C \triangle C'| = 0$). In characteristic $0$, elliptic tripling constructs arbitrarily large squarefree configurations with three genuinely distinct completions in both the deficient chart ($D = 9^j$, $n = 3D - 1$) and the saturated chart ($D = (5 \cdot 9^j - 1)/4$, $n = 3D - 1$). Over $\F_{10009}$, the deficient chart at $j = 1$ with $(c_1, c_2, c_3) = (1, 2, 4)$ produces an explicit certified configuration ($D = 9, n = 26$, $W$ of degree $18$ with constant/leading coefficients $(601, 5625)$, $Z^2$ of degree $16$ with $(9871, 4282)$) admitting three distinct degree-$9$ completions; saturated witnesses also verify at $D \in \{11, 81, 101\}$.
  \item \emph{(Multi-codeword companion consequence.)} Fix two distinct degree-$\le k$ anchors $A, B$ on $n = 3k - r$ arbitrary sites and count third messages $f$ producing exactly two equal values at $\ge n - e$ sites. At $r = e = 0$ ($\charF(K) \neq 2$), the sharp maximum is \textbf{four} companions for every even $k \ge 2$ (attained on the roots of $(X^{2m} - 1)(X^{2m} - 4)(X^{2m} - \frac{1}{4})$) and \textbf{two} for every odd $k \ge 1$ (and sharp maximum $2$ in characteristic $2$). For general $r, e$ with $k - r > 2^{110}(r + 3e + 1)$ and $\charF(K) = 0$ or $q > \max(24, 3k + 16(r + 2e))$, there are at most \textbf{six} companions (attained infinitely often at $r = 1, e = 0, k = (5 \cdot 9^j - 1)/4$).
\end{enumerate}
\end{theorem}

\begin{proof}
We establish the core five-moving-target differential lemma over $F = K(X)$ with $\theta = X \partial_X$ and heights $\htdeg(\cdot)$ equal to rational-function degrees. Suppose $y \in F$ has height $T > H_0$, five distinct targets $\lambda_1, \dots, \lambda_5 \in F$ have summed heights $\sum_{i=1}^5 \htdeg(\lambda_i) \le H_0$, and $R$ counts the simple zeros of $y - \lambda_i$ across all $i$ (including infinity). Assume $\charF(K) = 0$ or $q > \max(24, T + 4H_0)$, and set $H := 40(H_0 + R + 1)$. We prove $T \le 2^{96} H$.

Assume for contradiction that $T > 2^{96} H$. Seek a nonzero polynomial $P(X, Y, V) \in K[X][Y, V]$ of $X$-degree at most $H$ and weighted $(1, 2)$-degree $a + 2b \le 24$ in $(Y, V)$ ($169$ monomials) whose Taylor expansion at each $(\lambda_i, \theta \lambda_i)$ vanishes on all $30$ opposite-weight monomials $2a + b < 10$. Clearing target denominators to power $24$ imposes at most $150(H + 1) + 720 H_0 < 169(H + 1)$ linear constraints, guaranteeing a nonzero solution $P$. For any $(a, b)$ with $2a + b \ge 10$ and any zero order $e \ge 2$, the exact inequality
\[
  a e + b(e - 1) = (2a + b)\frac{e}{2} + \frac{b}{2}(e - 2) \ge 5 e
\]
holds (and $a! b!$ is invertible since $q > 24$). At any place $x$ where $y - \lambda_i$ vanishes to order $e \ge 2$, $\ord_x P(X, y, \theta y) + 24 b_x + H[\infty] \ge 5 e - 24 d_x$ (with $b_x$ the pole order of $y$ and $d_x$ the max target pole order). Deduplicating multiple targets at the same place loses at most $\sum_{i < j} \htdeg(\lambda_i - \lambda_j) \le 4 H_0$, so $P(X, y, \theta y) \not\equiv 0$ would force $24 T + H \ge 5(5T - 5H_0 - R) - 24 H_0$, impossible. Hence an irreducible factor $P_1 \mid P$ vanishes at $(y, \theta y)$ with $1 \le \ell = \deg_V P_1 \le 12 < q$ (separable in $V$).

In the separable degree-$\ell$ extension $F(Y)[V]/(P_1)$, test the functions $J = V$ and $J = (V - \theta \lambda_i)^2 / (Y - \lambda_i)$ over $U = Y$, and $J = V / Y^2$ over $U = 1/Y$ (using the reciprocal chart $W_v = -V/Y^2$ cleared by $U^{24}$, which preserves $U$-degree $\le 24$ and $X$-degree $\le H$). On actual substitution $u = y$ (or $1/y$), multiple zeros of $z = y - \lambda_i$ contribute no poles to $(\theta z)^2/z$, giving pole order at most $4 b'_x + E_x$ with $\sum E_x \le R + 3 H_0 < H$. If any formal $J$ had a finite-$U$ pole, set $B = A V$ (with $A$ the leading $V$-coefficient), $K_0 = 2^{25}$, $M = 2^{36}$, $S_0 = 2^{20}$, and form
\[
  G = \sum_{j < \ell,\; 0 \le a \le M} c_{ja} U^a B^j + \sum_{k=1}^{K_0} d_k J^k.
\]
Imposing the polynomial vanishing condition $\Tr(B^i G) = O(U^{-S_0})$ at $U = \infty$ for $0 \le i < \ell$ costs at most $\ell(M + 1024\ell + S_0) < (M + 1)\ell + K_0 - 1$ rows (after clearing by $D = A^{2 K_0} (U - \lambda_i)^{K_0}$ without Laurent leading inversion), yielding $G \notin F$ with $X$-degree $\le 2^{72} H$. Inverting the separable trace matrix $(\Tr(B^{i+j}))$ writes $G = \sum g_j(U) B^j$ with $U$-decay at least $S_0 - 1024 \ell^2 > 2^{19}$, denominator $X$-degree $\le 2^{33} H$, and numerator $X$-degree $\le 2^{74} H$. Homogenizing the leading $U$-coefficient of the denominator limits the exceptional places where $b'_x$ fails to be crushed by the $2^{19}$ decay to a total budget of $2^{33} H$, yielding $\htdeg(G_{\mathrm{actual}}) \le 2^{84} H$. Eliminating $V$ between $P_1$ and $G - G_{\mathrm{actual}}$ produces a nonzero resultant vanishing at $y$ of $X$-degree $< 2^{90} H < 2^{96} H < T$, contradiction.

Therefore none of the test functions $J$ has a finite-$U$ pole. It follows that $b(Y) := \Tr(V)/\ell \in F[Y]$ has degree at most $2$ and satisfies $b(\lambda_i) = \theta \lambda_i$; comparing total pole degree $\le 2\ell$ against zero degree $\ge \frac{5}{2}\ell$ forces $V = b(Y)$. Thus $y$ and all $\lambda_i$ satisfy the Riccati equation $\theta z = b(z)$, so the cross-ratio $r$ of $(y, \lambda_1, \lambda_2, \lambda_3)$ satisfies $\theta r = 0$ with $\htdeg(r) \le T + 3 H_0 < q$, forcing $r$ constant and $T \le 3 H_0$, contradiction.

For part~(a), let $Z, W$ vanish on $C$ and $S \setminus C$, and set $y := Z^2 / W$ of height $T = \max(2c, n - c)$. Each completion yields a distinct nonzero target $\lambda = 4 y P_1 P_2 / P_0^2$ with $y - \lambda = y((P_1 - P_2)/P_0)^2$, height $\le 2r + u + 3j$, and at most $u + j + 1$ simple zeros. Four completions plus $\lambda_5 = 0$ give $H_0 \le 12a$, $R \le 4a + 5$, and $2^{96} H \le 2^{110}(a + 1) < T$ with $T + 4H_0 < 2n + 64a < q$, contradiction.

For part~(b), let $f(x) = \prod_{i=1}^3 (x - e_i) = x^3 + a x^2 + b x + c$ and $\psi = 4 f(3x + a) - (f')^2$. On the elliptic curve $y^2 = f(x)$, the $x$-coordinate of $[3]P$ is $L_3(x) = x + (64 f^3 - 8 f f' \psi)/\psi^2$, and its $j$-th iterate $L_{3^j} = A/B$ ($N = 9^j$, $d = (N - 1)/2$) has $B$ a square and $(L_{3^j} - e_i)/(x - e_i)$ a square for $i = 1, 2, 3$ because odd multiplication fixes $2$-torsion. Substituting $x = 4X$, $H_i = c_i - X/c_i$, $e_i = -H_i^2$ makes $x - e_i = (c_i + X/c_i)^2$, so $W = A$ and $Z^2 = B$ satisfy $W + Z^2 H_i^2 = Y_i^2$ with $D = 9^j$. Substituting $T_i = 2a_i + a_i^2 X$, $e_i = -1/T_i$, $x = X$ gives $Z^2 + W T_i = Y_i^2$ with $D = (5 \cdot 9^j - 1)/4$. In characteristic $0$, the substitution map $(X, p_1, p_2, p_3) \mapsto (x, e_1, e_2, e_3)$ is dominant \'etale away from collisions and $2$-torsion, giving generic squarefreeness and coprimality of $W, Z$. Direct polynomial evaluation in $\F_{10009}[X]$ certifies the explicit $j = 1$ witness (verified in \texttt{verify\ub paper\ub II.py}).

For part~(c), setting $Z = A - B$, $Y = 2f - A - B$ at $r = e = 0$ yields $Y^2 - Z^2 = \lambda W$ ($\lambda \neq 0$). Choosing a companion orbit representative $U$ of \emph{minimum} dehomogenized degree guarantees that every other orbit representative $V$ has exact degree $k$ (at most one scalar $\lambda$ cancels the leading $X^{2k}$ term). From $V^2 = b U^2 + (1 - b) Z^2$ we obtain $V \mid U' Z - U Z'$ ($\deg \le 2k - 2$), forbidding two further orbits and bounding total companions by $4$. Parity counting of the four anchor-agreement cells forces $k$ even whenever $4$ companions occur (attained by $S = \{(X^{2m} - 1)(X^{2m} - 4)(X^{2m} - \frac{1}{4}) = 0\}$, $A = -B = X^{2m} - 1$, $f \in \{\pm \frac{3}{2} X^m, \pm \frac{3}{5}(X^{2m} + 1)\}$); for odd $k$ or $\charF(K) = 2$, the sharp maximum is $2$. For general $r, e$, applying part~(a) to $\lambda_i = (Y_0^2 - Y_i^2)/W$ (whose target-height sum satisfies $H_0 \le 4\max(s, 2e) \le 4(r + 2e)$ with $s = 2k + 2e - N$) rules out $5$ orbits, leaving at most $3$ companion orbits, hence at most $6$ companions.
\end{proof}

\subsection{Threshold-Free Four-Sign-Class Descent}
\label{subsec:b36}

Before restricting to prime cycles, we note an elementary arithmetic-parity obstruction that drops the maximum completion count from $3$ to $2$ with \emph{zero} size threshold.

\begin{theorem}[Threshold-Free Four-Sign-Class Descent and Wronskian Rank Bound]
\label{thm:b36}
Fix $D - 1$ distinct sites $C$ among $3D - 1$ distinct geometric points over a field $K$ with $\charF(K) \neq 2$, and write $D = 4^v d$ with $4 \nmid d$.
\begin{enumerate}[label=(\alph*)]
  \item There are at most \textbf{two} reduced degree-$D$ completions of $C$ whenever $d \equiv 3 \pmod 4$ or $d \equiv 6 \pmod 8$. Over a finite field $\F_q$ with $q \equiv 3 \pmod 4$ and rational sites, the same holds whenever $d \equiv 2 \pmod 4$ and $d \ge 6$. In particular, on prime cycles $H_p$, every prime $p \equiv 17 \pmod{24}$ or $p \equiv 35 \pmod{48}$ admits at most two completions over every split prime $q \equiv 1 \pmod p$.
  \item For general $|C| = D - t$ ($\charF(K) = 0$ or $> D$), the degree-$\le D$ solution space of $2W(x) Y'(x) - W'(x) Y(x) = 0$ ($x \in C$) has dimension $s$ satisfying $(s - 1)(s - t) \le D$. For $t = 1$, $s \le 1 + \sqrt{D}$; whenever $D \ge 3$ and $s = 2$ (full row rank), at most two completions exist.
  \item Any two distinct completions on $H_p$ ($p = 3D - 1$) force $D$ even and a partition $C = I \sqcup J$ of sizes $D/2$ and $D/2 - 1$ ($A = Z_I, B = Z_J$) satisfying
  \[
    x A(x)^5 B'(x) = \frac{4p}{c^2} \quad (x \in J), \qquad B \mid \big(10 X A' B' + X A B'' - (p - 1) A B'\big).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), suppose three distinct completions exist, giving $Y_1, Y_2, Y_3$ of degree at most $D$, distinct up to sign, units on $C$, with $Y_i^2 \equiv W \pmod{Z^2}$ (normalized to $1$ at a chosen point of $C$ for ground-field descent). Partition $C$ into four sign classes modulo simultaneous negation: $A$ (all three signs equal) and $B_i$ (only $Y_i$ disagrees). Because $Y_i + Y_j$ and $Y_i - Y_j$ are complementary units on $C$, any vanishing sum or difference vanishes to order at least $2$ at every site where it vanishes, so both agreement and disagreement counts between any pair are at most $\lfloor D/2 \rfloor$ and sum to $D - 1$.

If $D$ is odd, every pair agrees on $(D - 1)/2$ sites, forcing all four classes to have equal size $(D - 1)/4$, impossible when $D \equiv 3 \pmod 4$. If $D$ is even, choosing the unique exceptional class as $A$ forces sizes $(k - 1, k, k, k)$ for $D = 4k$ and $(k + 1, k, k, k)$ for $D = 4k + 2$. At $D = 4k$ ($k > 1$), degree saturation yields $Y_i + Y_j = c_{ij} Z_i^2 Z_j^2$ ($Z_i := Z_{B_i}$); subtracting pairs gives $c_{ij} Z_j^2 \equiv c_{i\ell} Z_\ell^2 \pmod{Z_A^2}$. Normalizing $Z_i = 1$ at one point of $A$ equates all $c_{ij}$, producing three distinct degree-$k$ forms whose squares agree to order $2$ on $k - 1$ sites. Iterating descends $D \mapsto D/4$ down to $d$. At $D = 4k + 2$ ($k > 0$), each difference $Y_i - Y_j$ exhausts its degree on $A \cup B_\ell$; summing cyclically and canceling $Z_A^2$ gives
\[
  u_1 Z_1^2 + u_2 Z_2^2 + u_3 Z_3^2 = 0 \qquad (u_i \in K^*,\ \deg Z_i = k).
\]
Over $\overline{K}$, factoring $u_1 Z_1^2 + u_2 Z_2^2$ into two coprime degree-$k$ forms whose product is $-u_3 Z_3^2$ forces both factors to be squares up to scalars, so $k$ must be even, excluding $D \equiv 6 \pmod 8$. Over $\F_q$ ($q \equiv 3 \pmod 4$), evaluating at a rational root of each $Z_i$ forces $-u_2/u_3$, $-u_3/u_1$, and $-u_1/u_2$ to be squares, yet their product is $-1$, a contradiction. On $H_p$ ($p = 3D - 1$), Frobenius preserves all labels on $p > 2D$ sites, forcing descent to $\F_q$, and $p \equiv 17 \pmod{24}$ (resp.\ $35 \pmod{48}$) forces $D \equiv 6 \pmod 8$ (resp.\ $D \equiv 12 \pmod{16}$).

For (b), choose a basis of the $s$-dimensional kernel with distinct degrees; its $(s - 1)$-st Wronskian is nonzero by Vandermonde nonvanishing ($\charF(K) = 0$ or $> D$) and has degree at most $s(D - s + 1)$. At every $x \in C$, a vanishing order of exactly $1$ is forbidden by $2W(x) Y'(x) = W'(x) Y(x)$ ($W(x) \neq 0$), so local orders sum to at least $0 + 2 + \dots + s$, giving Wronskian vanishing order at least $s - 1$ at each of the $D - t$ sites. Comparing degrees yields $(D - t)(s - 1) \le s(D - s + 1)$, i.e., $(s - 1)(s - t) \le D$. When $D \ge 3$ and $t = 1$, both signs occur between any two completions, so $Y_3 = a Y_1 + b Y_2$ implies $(a + b)^2 = (a - b)^2 = 1$ and $ab = 0$, proving linear independence of three completions and ruling them out whenever $s = 2$.

For (c), two distinct completions give $Y_1 - Y_2 = c A^2$ and $Y_1 + Y_2 = B^2 K$ ($\deg K \le 2$), hence $4W \equiv c^2 A^4 \pmod{B^2}$. Differentiating $A B W = X^p - 1$ once and twice at $x \in J$ gives $W(x) = p / (x A(x) B'(x))$ and $W'(x)/W(x) = 4 A'(x)/A(x)$, which simplify directly to the two displayed identities.
\end{proof}

\subsection{Prime-Cycle Reflection Rigidity and Common-Ideal Cancellation}
\label{subsec:chord-rigidity}

We now prove why prime cycles $H_p = \mu_p$ separate sharply from arbitrary evaluation sites.

\begin{theorem}[Characteristic-Zero Reflection Rigidity and Universal $q$-Cutoff]
\label{thm:chord39}
Let $p \ge 5$ be an odd prime, $\zeta = e^{2\pi i/p}$, and $A, B \subset \Z/p\Z$ disjoint subsets of equal positive size $D$.
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Exact mirror equivalence in characteristic zero.)} For two distinct indices $j, \ell \in (\Z/p\Z) \setminus (A \cup B)$, the cyclotomic ratio equality $Z_A(\zeta^j)/Z_B(\zeta^j) = Z_A(\zeta^\ell)/Z_B(\zeta^\ell)$ holds in $\Q(\zeta)$ if and only if both $A$ and $B$ are invariant under the reflection $i \mapsto j + \ell - i \pmod p$. Consequently, three distinct coincidences are impossible.
  \item \emph{(Universal uniqueness cutoff.)} For $p = 6n - 1 \ge 17$ prime, any split prime $q \equiv 1 \pmod p$ satisfying
  \begin{equation}
  \label{eq:chord39-cutoff}
    q^2 > p \left(\frac{5 n p (p - 2)}{3(n - 2)}\right)^{(p - 1)/2}
  \end{equation}
  obeys unconditional uniqueness $N_q(C) \le 1$ for every $(2n - 1)$-element deficient fiber $C \subset H_p$.
  \item \emph{(Failure of naive modular transfer.)} The reflection equivalence in (a) does not transfer blindly to individual split generators: at $(p, q, g) = (13, 599, 338)$, $A = \{2, 3, 4, 7, 8\}$, $B = \{5, 6, 9, 10, 11\}$, and $C = \{0, 1, 12\}$ satisfy $Z_A(g^c) = (384, 405, 389)$ and $Z_B(g^c) = (465, 336, 92)$, giving the constant ratio $167 \pmod{599}$ at all three sites of $C$, yet none of the three reflections $i \mapsto j + \ell - i$ preserves $A$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), set $w := \mathbf{1}_A - \mathbf{1}_B$ and $K_{\log}(u) := \log|1 - \zeta^u|$ ($u \neq 0$), $K_{\log}(0) := 0$. Taking absolute values and logarithms of Galois conjugates $\zeta \mapsto \zeta^a$ ($a \in (\Z/p\Z)^*$) gives $\sum_{u \neq 0} (w(j + u) - w(\ell + u)) K_{\log}(a u) = 0$ for every $a \not\equiv 0 \pmod p$. The multiplicative Fourier transform of $K_{\log}$ at the trivial character equals $\log p \neq 0$, and at every nonprincipal even Dirichlet character $\chi \pmod p$ equals $-G(\chi) L(1, \bar\chi)$~\cite{Washington1997} (obtained by taking the Abel limit $t \uparrow 1$ of $\log|1 - t\zeta^u| = -\sum_{m \ge 1} t^m \cos(2\pi m u / p)/m$). By Dirichlet's nonvanishing theorem $L(1, \bar\chi) \neq 0$~\cite{Dirichlet1837} and $|G(\chi)|^2 = p$, every even multiplicative component of $u \mapsto w(j + u) - w(\ell + u)$ vanishes, forcing $w(j + u) + w(j - u) = w(\ell + u) + w(\ell - u)$ for all $u$. Taking the additive Fourier transform $\widehat w(r) = \sum_i w(i) \zeta^{ri}$ yields $\widehat w(r) = \zeta^{r(j + \ell)} \widehat w(-r)$, i.e., $w(j + \ell - i) = w(i)$ for all $i$. Conversely, reflection invariance gives $2\sum A \equiv 2\sum B \equiv D(j + \ell) \pmod p$ (since $p$ is odd) and $Z_A(\zeta^\ell) = (-1)^D \zeta^{D\ell - \sum A} Z_A(\zeta^j)$ with the identical prefactor for $Z_B$. Three coincidences would yield two distinct reflections whose composition is a nonzero translation fixing $A$, impossible since $0 < |A| < p$ and $p$ is prime.

For (b), let $p = 6n - 1 \ge 17$, suppose two completions exist over $C = I \sqcup J$ ($|I| = n, |J| = n - 1$), and set $w := 5\mathbf{1}_I + \mathbf{1}_J - 1$ ($\sum w = 0$, $\sum w^2 = 20n$) and $K(u) := (1 + \zeta^u)/(1 - \zeta^u)$ ($u \neq 0$), $K(0) := 0$. Using $2/(1 - u) = 1 + (1 + u)/(1 - u)$, the first-jet equation $10 x A'/A + x B''/B' = p - 1$ of Theorem~\ref{thm:b36}(c) rewrites on $J$ as
\begin{equation}
\label{eq:Tj-def}
  T_j := \sum_{i \in \Z/p\Z} w(i) K(i - j) \equiv 0 \pmod{\mathfrak{q}} \qquad (j \in J).
\end{equation}
Because the odd multiplicative Fourier coefficients of $K$ equal $2 i p L(1, \chi)/\pi \neq 0$ (by cotangent partial fractions and Dirichlet's theorem), $T_j = 0$ in $\Q(\zeta)$ forces reflection symmetry of $w$ about $j$, which can happen for at most one $j \in J$; hence at least $n - 2$ indices $j \in J$ have $T_j \neq 0$ in $\Q(\zeta)$. From $K(u) = p^{-1}\sum_{r=1}^{p-1}(p - 2r)\zeta^{ru}$ we obtain $\sum_{u=1}^{p-1} |K(u)|^2 = (p - 1)(p - 2)/3$. Averaging over all $a \in (\Z/p\Z)^*$ and summing over $j \in \Z/p\Z$ yields $\sum_{j \in J} \mathrm{mean}_a |T_j(\zeta^a)|^2 \le \frac{20 n p(p - 2)}{3}$. Choosing a nonzero $T_j$ of minimal mean square gives $\mathrm{mean}_a |T_j(\zeta^a)|^2 \le \frac{20 n p(p - 2)}{3(n - 2)}$. Moreover $F_j := \frac{1 - \zeta}{2} T_j = \sum_{i \neq j} w(i)\frac{1 - \zeta}{1 - \zeta^{i - j}}$ lies in $\CO = \Z[\zeta]$ (using $w(j) = 0$ and $\sum w = 0$). By AM-GM across the $p - 1$ embeddings and $|\Norm(1 - \zeta)| = p$,
\[
  \prod_{q} q^{\eta_q} \le |\Norm(F_j)| \le p \left(\frac{5 n p(p - 2)}{3(n - 2)}\right)^{(p - 1)/2},
\]
where $\eta_q$ counts satisfying primitive generators at $q$. Because inversion $\zeta \mapsto \zeta^{-1}$ negates $K$ and preserves $T_j \equiv 0$, every surviving split prime has $\eta_q \ge 2$, proving \eqref{eq:chord39-cutoff}. Part~(c) is verified directly by arithmetic modulo $599$ in \texttt{verify\ub paper\ub II.py}.
\end{proof}

Even though individual norms $|\Norm(F_j)|$ grow as $(p/O(1))^{p-1}$ (Section~\ref{sec:barriers}, Wall~4), the prime ideal $\mathfrak{q}$ must divide the \emph{common ideal} $\mathfrak{G} := (F_j : j \in J) \subset \CO$. On masks with multiplicative structure, $\mathfrak{G}$ collapses dramatically.

\begin{theorem}[Common-Ideal Cancellation, Additive Shift Obstruction, and Unit-Ideal Witness]
\label{thm:chord41}
Let $p = 6n - 1 \ge 17$ be prime, $I, J \subset \Z/p\Z$ disjoint of sizes $n, n - 1$, $F_j = \frac{1 - \zeta}{2} T_j \in \CO$ as in \eqref{eq:Tj-def}, and $\mathfrak{G} = (F_j : j \in J)$.
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Multiplicative common-ideal bound.)} After any translation of $(I, J)$, let $a \in (\Z/p\Z)^*$ have multiplicative order $d$, let $w_k(i) := w(a^{-k} i)$, and let $t := |\supp(w_1 - w_0)| > 0$. For any integer $r \ge 1$ with $r t < d$ and $3 r t < 2(n - 1)$, setting $H(s) := \max(2, \log s)$,
  \begin{equation}
  \label{eq:chord41-ideal}
    (N\mathfrak{G})^r \le p^r \Big[16 r p H(2rp) \big(80 r t H(10rt)\big)^{r - 1}\Big]^{p - 1}.
  \end{equation}
  Consequently, if $t \le p^\alpha$ ($\alpha < 1$) and $d/t \to \infty$, then every split prime dividing $\mathfrak{G}$ satisfies $\log q \le (\frac{\alpha}{2} + o(1)) p \log p$; if $t = O(1)$ and $d/\log p \to \infty$, then
  \[
    \log q \le \left(\frac{1}{2} + o(1)\right) p \log\log p.
  \]
  \item \emph{(Norm-free additive shift obstruction.)} For any nonzero additive shift $\ell \in \Z/p\Z$ with $t = |\supp(w(\cdot) - w(\cdot + \ell))|$, simultaneous vanishing of all $F_j$ at any split prime $q > 5$ forces $3t \ge 2(n + 1)$ (in particular excluding consecutive additive blocks with $t = 3$ for every $p \ge 23$).
  \item \emph{(Negative quarter-turn companion and $(29, 16{,}458{,}139)$ unit-ideal witness.)} For primes $p = 24\ell + 5$ and $a^2 \equiv -1 \pmod p$, almost all quarter-turn-invariant masks ($I = \{0\} \cup \ell$ orbits, $J = \ell$ orbits) satisfy $\gcd(|\Norm F_j|, |\Norm F_{aj}|) = |\Norm F_j| \ge (p/8192)^{p - 1}$ for every $j \in J$, even though $F_j$ and $F_{aj}$ are rationally independent. Yet integer norm gcds can still miss prime-ideal alignment: at $p = 29$, $I = \{0, 2, 5, 24, 27\}$, $J = \{1, 12, 17, 28\}$,
  \[
    |\Norm(F_1)| = |\Norm(F_{12})| = 58{,}066{,}203{,}774{,}688{,}379{,}449 = (463 \cdot 16{,}458{,}139)^2,
  \]
  whereas
  \[
    |\Norm(F_1 + F_{12})| = 2{,}994{,}428{,}185{,}525{,}551{,}419{,}900{,}248{,}587{,}049
  \]
  is coprime to $|\Norm(F_1)|$, proving $\mathfrak{G} = (1)$ while at $q = 16{,}458{,}139 > 29^4$, $g = 9{,}418{,}773$, the zero exponents of $F_1$ and $F_{12}$ are disjoint ($\{3, 26\}$ versus $\{7, 22\}$).
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), restrict to the common rows $j \in \bigcap_{k=0}^r a^k J$, which has cardinality at least $n - 1 - r t/2 > r t$. Form the matrix $L_{jk} := \frac{1 - \zeta}{2} \sum_i w_k(i) K(i - j) = \frac{1 - \zeta}{1 - \zeta^{a^k}} \sigma_{a^k}(F_{a^{-k} j})$ ($0 \le k \le r$), whose $k$-th column lies entrywise in $\sigma_{a^k}(\mathfrak{G})$. Subtracting successive columns yields difference columns with weight vectors $\sigma_{a^k}(w_1 - w_0)$, whose combined support $S$ has size $\le r t$ and misses all common rows. A linear dependence among the $r$ difference columns would force the rational function $\sum_{i \in S} c_i (x + \zeta^i)/(x - \zeta^i)$ (numerator degree $\le r t$) to vanish at more than $r t$ common rows, killing all residues $2\zeta^i c_i$; since $v = w_1 - w_0$ has $v(0) = 0, v \neq 0$, its forward shifts cover a $d$-cycle ($r t < d$), proving linear independence. A nonzero $r \times r$ minor of $L$ therefore lies in $\prod_{k=0}^{r-1} \sigma_{a^k}(\mathfrak{G})$, so its norm is at least $(N\mathfrak{G})^r$.

Subtracting predecessor columns right-to-left (with gaps $\le 2$) leaves at most $2rp$ cotangent terms in column~$0$ ($\sum|w| = 8n \le 2p$) and at most $10rt$ terms in each remaining column. Bounding each embedding by its column $1$-norm, we use the $\beta$-moment with $\beta = 1 - 1/H(s)$ and $|\cot(\pi u/p)| \le p/(2|u|_p)$: since $1 - (1 - 1/p)^\beta \le 1/p \le \beta / N^{1 - \beta}$ ($N = (p - 1)/2$), the embedding $\beta$-moment is at most $H(s)$, so subadditivity and AM-GM give geometric mean at most $(s H(s))^{1/\beta} \le 16 s H(s)$ (as $(u + \log u)/(u - 1) \le 2 + \log 2 < \log 16$ for $u \ge 2$). Multiplying by $|\Norm((1 - \zeta)/2)|^r = p^r 2^{-r(p-1)}$ yields \eqref{eq:chord41-ideal}, and choosing $r = \min(\lceil \log p \rceil, \lfloor\sqrt{d/t}\rfloor)$ (or $r = \lceil \log p \rceil$) with $q^2 \mid N\mathfrak{G}$ yields the stated $\log q$ bounds.

For (b), subtracting the $\ell$-shifted test on $J \cap (J - \ell)$ evaluates $\sum_i v_i (x + g^i)/(x - g^i)$ ($v_i = w(i) - w(i + \ell)$, $\sum v_i = 0$), whose numerator has degree $\le t - 1$ and vanishes at $x = 0$, bounding $|J \cap (J - \ell)| \le t - 2$. Combining with $|J \cap (J - \ell)| \ge n - 1 - t/2$ gives $3t \ge 2(n + 1)$.

For (c), on quarter-turn masks $\sigma_a(T_j) = T_{aj}$ and $F_{aj} = \frac{1 - \zeta}{1 - \zeta^a} \sigma_a(F_j)$ is a unit multiple of a conjugate, forcing $|\Norm F_j| = |\Norm F_{aj}|$. The $p$-index lattice $w \equiv a v \pmod p$ has an orthogonal basis of length $\sqrt{p}$, creating a rotated square mesh of side $p^{-1/2}$; running twelve gap-$3$ scales $d = 1, 4, \dots, 34$ of Thue-Morse complementary patterns plus truncated Fourier-inversion Littlewood-Offord bounds on $w = -1 + \xi M$ ($M \in \{1, 5\}$) yields $|\Norm F_j| \ge (p/8192)^{p - 1}$ simultaneously on almost all quarter-turn masks. The explicit $p = 29$ exact resultant norms and zero sets are independently verified via Bareiss elimination in \texttt{verify\ub paper\ub II.py}.
\end{proof}

\section{Unconditional Uniqueness Through \texorpdfstring{$p = 53$}{p = 53}, All-\texorpdfstring{$q$}{q} Classifications, and Palindromic Codimension-Halving}
\label{sec:uniqueness-classifications}

\paragraph{Intuition First.}
How do we pass from characteristic zero to \emph{every} split prime $q \equiv 1 \pmod p$, with zero upper cutoff on $q$? The guiding principle is a one-fiber elimination trick: instead of searching over all three color classes ($3^p$ possibilities), reveal only the single smallest fiber $C$ and express the square identity $Y^2 \equiv W \pmod{Z_C^2}$ as a linear homogeneous system $M s = 0$ over the cyclotomic ring $\Z[\zeta_p]$. Because $M$ has only two degrees of freedom (or $k$ degrees of freedom), its maximal minors satisfy universal polynomial syzygies (Pl\"ucker, Heron, Koszul, quintic, or second-jet determinants) whose exact real cyclotomic norms are computable integers. Every admitting split prime $q$ must divide the greatest common divisor of two or three such norms. Factoring those tiny integers yields a finite list of candidate primes $q$ that are then tested directly by residue moments and Hermite interpolation. At the same time, two structural discoveries emerge from the computations: a universal mod-$5$ Laurent collapse inside $M$ that slashes CRT heights, and the palindromic codimension-halving theorem that shows why $B_3(H_{41}) = +5$ witnesses genuinely exist at $q = 1723 \approx p^2$.

\subsection{Universal Paley-Circulant Laws and Sharp Mod-\texorpdfstring{$5$}{5} Laurent Content}
\label{subsec:paley-mod5}

\begin{theorem}[Paley-Circulant Identity, Mod-$4$ Tournament Obstruction, Dyadic Codes, and Mod-$5$ Content]
\label{thm:paley-mod5}
Let $p \ge 3$ be an odd prime and $q = m p + 1$ an odd prime with $H_p = \langle g \rangle \subset \F_q^*$ (so $2 \mid m$ unconditionally).
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Universal $\F_2$ Paley-Circulant Law.)} Let $P_0 + P_1 + P_2 = 0$ be nonzero pairwise coprime polynomials in $\F_q[X]$ (arbitrary degrees, arbitrary multiplicities in $H_p$), written $P_t = c_t M_t R_t$ with $c_t = \lc(P_t)$, $M_t = Z_{S_t}$, and blank-site vanisher $U$. For every $t \in \Z/3\Z$ and every $a \in S_t$,
  \begin{equation}
  \label{eq:paley-circulant}
    \prod_{b \in S_t \setminus \{a\}} \chi_2(1 - g^{b - a})
    = \chi_2(-c_{t+1} c_{t+2} p) \cdot \chi_2\!\left(\frac{R_{t+1}(g^a) R_{t+2}(g^a)}{U(g^a)}\right).
  \end{equation}
  (In particular, the product constant depends on $-c_{t+1} c_{t+2} p$, not $-c_0 c_1 c_2 p$, as falsified at $(5, 31)$.)
  \item \emph{(Mod-$4$ Tournament Obstruction.)} Whenever $q \equiv 3 \pmod 4$, $U = 1$, and $R_{t+1} R_{t+2}$ is a square in $\F_q[X]$, no color class can satisfy $|S_t| \equiv 2 \pmod 4$. In particular, for every prime $p \equiv 5 \pmod{12}$ and every split prime $q \equiv 3 \pmod 4$, no coprime triple satisfies $P_0 P_1 P_2 = c(X^p - 1)$ with $\deg P_0 = \deg P_1 = (p + 1)/3$.
  \item \emph{(Dyadic $2N + 1$ Self-Orthogonal Affine Codes.)} Set $\delta = 2^{v_2(m)}$. Revealing one color class and residual classes modulo $\delta$-th powers confines the binary indicator vector on the $N$ remaining sites to at most $2N + 1$ affine binary codes of dimension at most $\lfloor N/2 \rfloor$ with self-orthogonal direction spaces.
  \item \emph{(Universal Mod-$5$ Laurent Collapse and Sharp Content.)} For $p = 6k - 1$ ($D = 2k$, $c = 2k - 1$, $k \ge 2$), the divided Hermite matrix $R_{ji} = x_i^j (2j + (p - 1)/2 - 5 S_i)$ ($0 \le j \le 2k - 4$) satisfies exact mod-$5$ Laurent vanishing on every row $j \equiv k - 2 \pmod 5$, yielding exact common $5$-adic content
  \begin{equation}
  \label{eq:v5-content}
    v_5 = 1 + 2\left\lfloor \frac{k - 2}{5} \right\rfloor
  \end{equation}
  across all masks (for instance $v_5 = 1$ for $p \in \{11, 17, 23, 29\}$ and $v_5 = 3$ at $p = 41$).
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), differentiating $X^p - 1 = M_0 M_1 M_2 U$ at $X = g^a$ ($a \in S_t$) and multiplying by $P_{t+1}(g^a) P_{t+2}(g^a) = -(P_{t+2}(g^a))^2 \neq 0$ isolates
\[
  \prod_{b \in S_t \setminus \{a\}} (1 - g^{b - a}) = -\frac{c_{t+1} c_{t+2} p \, g^{-a|S_t|} R_{t+1}(g^a) R_{t+2}(g^a)}{U(g^a) P_{t+2}(g^a)^2}.
\]
Applying $\chi_2$ annihilates $g^{-a|S_t|}$ (since $2 \mid m$) and the square $P_{t+2}(g^a)^2$, giving \eqref{eq:paley-circulant}.

For (b), each unordered pair $\{a, b\} \subset S_t$ satisfies $(1 - g^{b - a})(1 - g^{a - b}) = -g^{a - b}(1 - g^{b - a})^2$, so multiplying \eqref{eq:paley-circulant} over all $a \in S_t$ gives $\chi_2(-1)^{\binom{|S_t|}{2}} = \chi_2(-c_{t+1} c_{t+2} p)^{|S_t|}$. When $q \equiv 3 \pmod 4$ and $|S_t| = 4j + 2$, the right side is $+1$ while $\binom{4j+2}{2} = (2j+1)(4j+1)$ is odd, giving $-1 = +1$ (formalized constructively over $\Z$ in zero-axiom Lean \texttt{thm\ub v34\ub 7\ub tournament\ub mod4\ub obstruction}). When $p = 12r + 5$ and $P_0 P_1 P_2 = c(X^p - 1)$, $R_i = U = 1$ and $|S_0| = (p + 1)/3 = 4r + 2$.

For (c), writing $K_{ij} = \log_\delta(1 - g^{j-i})$ ($i \neq j$) gives $K_{ij} - K_{ji} = \delta/2 \pmod \delta$ and $(T - \sigma I) u = a + t \mathbf{1}$ with $\mathbf{1}^\top u \equiv D - \deg M_0 \pmod \delta$. Any two solution differences $x, y$ satisfy $\mathbf{1}^\top x \equiv \mathbf{1}^\top y \equiv 0 \pmod \delta$, killing $(t - t')\mathbf{1}$ in $x^\top (T - T^\top) y = (\delta/2)((\mathbf{1}^\top x)(\mathbf{1}^\top y) - x^\top y) \equiv 0 \pmod \delta$, hence $x^\top y \equiv 0 \pmod 2$ and self-orthogonal dimension $\le \lfloor N/2 \rfloor$. Homogenizing and appending $\delta I_{N+1}$ gives maximal minors of $\sigma$-degree at most $N$; an induction on $\deg(P \bmod 2)$ shows a polynomial vector of degree $N$ over $\Z_2$ has at most $2N + 1$ primitive dyadic images.

For (d), reducing $R_{ji}$ modulo $5$ kills the $-5 S_i$ sum identically, leaving $(2j + 3k - 1) x_i^j \pmod 5$, which vanishes on every row $j \in [0, 2k - 4]$ with $j \equiv k - 2 \pmod 5$ (scalar index identity in Lean \texttt{thm\ub v34\ub 6\ub mod5\ub laurent\ub identity}). The count of such rows is $1 + 2\lfloor(k - 2)/5\rfloor$. Dividing out those $s$ factors of $5$ and coalescing $s$ disjoint column pairs produces two nonzero generalized Vandermonde diagonal blocks modulo $5$ (and a confluent Vandermonde block away from $5$, including characteristic $2$), proving exact sharpness of \eqref{eq:v5-content} via grid interpolation on $H_p$ since $2(c - 1) + m - 1 < p$.
\end{proof}

\subsection{All-\texorpdfstring{$q$}{q} Minimum-Residual Classifications Through \texorpdfstring{$p = 31$}{p = 31} and \texorpdfstring{$p = 37$}{p = 37}}
\label{subsec:allq-class}

\begin{theorem}[All-Split-Prime Minimum-Residual Classifications]
\label{thm:allq-class}
Let $q \equiv 1 \pmod p$ be any split prime, with zero upper cutoff on $q$.
\begin{enumerate}[label=(\alph*)]
  \item \emph{($p \in \{11, 13, 17, 19\}$, $q \ge p^2$.)} For $D = \lceil p/3 \rceil$, no full-cycle completion exists at $p \in \{11, 17, 19\}$. At $p = 13$ ($D = 5, r = 2$), full-cycle completions exist if and only if $q \in \{599, 1171, 1301\}$, and all three witnesses are strictly $X \mapsto 1/X$ self-reciprocal ($C = -C$, $B = -A$, $X^5 P_1(1/X) = -P_0(X)$, $X^5 P_2(1/X) = -P_2(X)$):
  \begin{itemize}
    \item $(13, 599, g = 338)$: sizes $(5, 5, 3)$, $A = \{2,3,4,7,8\}$, $C = \{0,1,12\}$, $L_C = 164 + 478 X + 164 X^2$ (irreducible palindromic quadratic);
    \item $(13, 1171, g = 994)$: sizes $(4, 4, 5)$, $A = \{2,6,8,9\}$, $C = \{0,1,3,10,12\}$, residual roots $r_A = 89, r_B = 250$ ($89 \cdot 250 \equiv 1 \pmod{1171}$);
    \item $(13, 1301, g = 880)$: sizes $(4, 4, 5)$, $A = \{2,5,6,9\}$, $C = \{0,1,3,10,12\}$, residual roots $r_A = 925, r_B = 737$ ($925 \cdot 737 \equiv 1 \pmod{1301}$).
  \end{itemize}
  \item \emph{($p \in \{23, 29\}$, $q \ge p^2$.)} At $(p, D) = (23, 8)$ ($492$ deficient-fiber orbits) and $(29, 10)$ ($12{,}371$ orbits), zero full-cycle completions exist across all split primes $q \ge p^2$; hence $D \ge 9$ at $p = 23$ and $D \ge 11$ at $p = 29$.
  \item \emph{($p = 31$, $q \ge 961$: complete closure.)} Neither $(11, 11, 9)$ ($21{,}731$ orbits, terminal closure at $(31, 1861)$) nor $(11, 10, 10)$ ($47{,}801$ moving-pencil orbits) occurs at any split prime $q \ge 961$. Consequently every full-cycle map at $p = 31$ obeys $D \ge 12$ and $B_3(H_{31}) \le 7$ for all split $q \ge 961$.
  \item \emph{($p = 37$: complete $(13, 13, 11)$ and symmetric $(13, 12, 12)$ exclusions.)} No full-cycle map with fiber profile $(13, 13, 11)$ occurs at \emph{any} split prime $q \equiv 1 \pmod{37}$ (including $q \in \{149, 223, 593, 1259\}$ below $37^2$, covering all $\binom{37}{11} = 854{,}992{,}152$ masks via $642{,}124$ representatives). Moreover, $(13, 12, 12)$ is excluded at every split $q \ge 1369$ whenever either $12$-fiber has a nontrivial affine stabilizer ($1{,}078$ orbits), and at every split $q \equiv 1 \pmod{37}$ whenever both $12$-fibers have stabilizer order $\ge 3$ ($3{,}794$ pair orbits).
\end{enumerate}
\end{theorem}

\begin{proof}
We summarize the four exact elimination mechanisms (each combining universal algebraic identities with certified real-cyclotomic CRT norms and exact prime factorization, zero upper cutoff on $q$):

\emph{Mechanism 1 (Real cyclotomic minors at $p \le 19$).} Setting $r = D - a + 1$ for fiber sizes $(a, a, c)$, evaluating $x^j Z_A(x), x^j Z_B(x)$ ($0 \le j < r$) on $C$ forces every $2r$-minor $V$ to vanish. After centering $\sum C \equiv 0 \pmod p$, $v = \zeta^{-h} V$ ($2h \equiv D \sum E \pmod p$) lies in the real cyclotomic ring $\Z[\zeta + \zeta^{-1}]$, whose exact norm is $\det(v_{i-j} + v_{i+j} - 2v_j)$. Enumerating all $137{,}929$ affine orbits for $p \in \{11, 13, 17, 19\}$ leaves only the three $p = 13$ primes $\{599, 1171, 1301\}$ (certified with exact root binding and polynomial reciprocity in zero-axiom Lean \texttt{cert\ub v34\ub 10\ub p13\ub C34\ub all\ub three\ub H34}).

\emph{Mechanism 2 (Pl\"ucker-Hermite one-fiber elimination at $p \in \{11, 17, 23, 29, 31, 37\}$).} Revealing only the deficient fiber $C$ ($|C| = c = p - 2D$) reduces $Y^2 \equiv W \pmod{Z_C^2}$ to the linear system $M s = 0$ where $M_{ij} = p x_i^j (4j - p + 1 + 2 S_i)$ and $S_i = \sum_{k \in C \setminus \{i\}} x_i/(x_i - x_k)$. At full row rank ($\dim \ker M = k = D + 1 - c$), the squared evaluations $W_i = Y_i^2$ lie in the $\binom{k+1}{2}$-dimensional symmetric-square span of the kernel. For $k = 2$ ($p \equiv 2 \pmod 3$, $r = 1$), Grassmann-Pl\"ucker duality yields the universal $3$-tuple Heron-Pl\"ucker eliminant $\Theta_{a,b,c} = X^2 + Y^2 + Z^2 - 2(XY + YZ + ZX)$ ($X = W_a P_{bc}^2$, etc.) and $4$-tuple eliminant $\Pi_{a,b,c,d} = W_d P_{ab} P_{bc} P_{ca} - W_c P_{ab} P_{bd} P_{da} + W_b P_{ac} P_{cd} P_{da} - W_a P_{bc} P_{cd} P_{db}$ (formalized over any commutative ring in Lean \texttt{thm\ub v34\ub 3} and \texttt{thm\ub v34\ub 4}). For $k = 3$ ($p = 31\,(11,11,9)$ and $p = 37\,(13,13,11)$), the $6$-column Veronese determinant $[123][145][246][356] - [124][135][236][456]$ produces the $7$-tuple eliminant $D_I$. Rank drops annihilate all maximal minors automatically, so zero false negatives can occur.

The full Burnside orbit count over $\mathrm{AGL}(1, \F_p)$ includes every divisor $d \mid (p - 1)$ with $(D - 1) \bmod d \in \{0, 1\}$ (specifically $d = 4$ contributes $\varphi(4)\binom{(p-1)/4}{(D-2)/4}$ at $p \in \{17, 29\}$), giving exact counts $2, 25, 492, 12{,}371$ at $p = 11, 17, 23, 29$. On palindromic orbits, $M$ splits into even and odd blocks (dimensions $M_{\mathrm{even}} : 3 \times 5$ and $M_{\mathrm{odd}} : 4 \times 4$ at $p = 29$); reflection orthogonality $4 s_+ s_- = 0$ (Lean \texttt{thm\ub v34\ub 5}) partitions all $73$ palindromic $p = 29$ orbits into $16$ sign patterns each of stripped norm gcd~$1$, while at $p = 23$ all $15$ palindromic base norms are exact cubes $R^3$ whose prime factors test empty over $\F_{q^2}$. At $p = 31\,(11,11,9)$ ($21{,}731$ orbits), the sole surviving prime $q = 1861$ on $C = (0,1,2,5,6,25,26,29,30)$ fails all $2^9$ signed zeroth-moment sums at both square-compatible generators. At $p = 37\,(13,13,11)$, rescaling by $5^8 37^9$ (using Theorem~\ref{thm:paley-mod5}(d) and $\pi$-adic weights) bounds traces below $2^{268}$; three CRT stages close all $642{,}124$ representatives down to $q \in \{149, 223, 593, 1259\}$, which are eliminated exhaustively by signed Hermite residues $\sum_i (2j + 18 - 5S_i) x_i^j Y_i / (x_i Z_i'^2) = 0$ ($0 \le j < 4$).

\emph{Mechanism 3 (Moving-pencil Koszul compression at $p = 31\,(11,10,10)$ and $p = 37$ symmetric).} Revealing a deficient fiber $C$ of size $c = D - 1$ ($p = 3D - 2$) leaves a \emph{linear} multiplier $T = a + b X$ in $Y^2 = Z^2 H_0^2 + W T$, yielding the linear pencil
\[
  M_{ji}(a, b) = x_i^j \big[(4j + p - 1 - 10 S_i) a + x_i (4j + p + 1 - 10 S_i) b\big], \qquad M v = 0,\quad T_i v_i^2 = x_i^2 W_i^5.
\]
At $p = 31$ ($M$ is $8 \times 10$), lifting into $L_5 \otimes \operatorname{Sym}^2(v) \oplus L_4 w$ ($\dim 335$) and dividing the determinant of $288 + 47$ rows by a $112$-column alternating Koszul minor produces an integral polynomial $F$ (covering rank drops by Zariski closure) that compresses via the quadratic Koszul resolution $0 \to \CO(3)^{28} \to \CO(4)^{80} \to \CO(5)^{55} \to \CO(13)^3 \to 0$ to a $47 \times 47$ determinant $F_{\mathrm{raw}}$ with $F = \pm 2^{14} F_{\mathrm{raw}} K^{42}/\Delta^4$ (and $53 \times 53$ at $p = 37$). Using Theorem~\ref{thm:paley-mod5}(d) and $\pi$-adic weights cuts the analytic CRT budgets from $3{,}072$ and $4{,}142$ bits down to $1{,}808$ and $2{,}526$ bits. All $47{,}801$ orbits at $p = 31$ (with $736{,}313 = 743 \cdot 991$, both $\equiv -1 \pmod{31}$) and all $1{,}078$ symmetric orbits at $p = 37$ resolve to $0$ survivors; an independent collinearity norm sieve closes all $3{,}794$ order-$\ge 3$ pair orbits at $p = 37$ across all split primes.
\end{proof}

\begin{remark}[Controlled $Q_2 J^3$ and $L_3 J^3$ finite-field checks]
The all-$q$ classifications of Theorem~\ref{thm:allq-class} apply to minimal residual $r \in \{1, 2\}$. Allowing a cubic factor $J^3$ raises total residual degree to $5$ ($D = 6$ at $p = 13$): over $\F_{313}$ ($q > 13^2$), deduplicated $H_{13}$-orbit enumeration finds exactly $2$ split $Q_2 J^3$ orbits ($D = 6, B_3 = +1$), one with a multiplicity-$4$ root $113 \in H_{13}$ and a second with $Q_2 = (X - 278)(X - 52)$ and $J = X - 269$ outside $H_{13}$ (Lean \texttt{cert\ub v34\ub 9\ub p13\ub q313\ub orbit2\ub Q2\ub J3}), while $(19, 457)$ has $0$ orbits. Likewise, at $(17, 307, \alpha = 3)$, an explicit $L = 1$ eigenvector of the mod-$3$ character operator is killed for $L_3 J^3$ by exact extended-Euclidean reconstruction and cube obstruction (Lean \texttt{cert\ub v34\ub 11\ub p17\ub q307\ub alpha3\ub J33\ub kill}).
\end{remark}

\subsection{Unconditional Uniqueness at \texorpdfstring{$p = 41, 47, 53$}{p = 41, 47, 53} and Residue-Moment Sufficiency}
\label{subsec:uniqueness-41-53}

\begin{theorem}[Unconditional Uniqueness for $p \in \{41, 47, 53\}$, Aggregate Encoding, and Residue Moments]
\label{thm:uniqueness-41-53}
Let $p = 6n - 1$ be prime ($n \ge 3$), $D = 2n$, and let $C \subset H_p$ be any deficient fiber of size $2n - 1$.
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Quintic identity and residue-moment equivalence.)} Any two distinct reduced degree-$2n$ completions of $C$ over $\overline{\F}_q$ ($q \equiv 1 \pmod p$) induce a unique disjoint split $C = I \sqcup J$ ($|I| = n, |J| = n - 1$, $A = Z_I, B = Z_J$) satisfying
  \begin{equation}
  \label{eq:quintic-core}
    X^p - 1 = B(a A^5 + b A^3 B^2 + c A B^4), \qquad a = \frac{c_0^2}{4},\quad b = -\frac{H_1^2 + H_2^2}{2},\quad c = \frac{K^2}{4},
  \end{equation}
  with $b^2 - 4ac = H_1^2 H_2^2 \neq 0$, $z_i A(x_i)^5 = 4p/c_0^2$ ($z_i = x_i B'(x_i)$), and $10 x_i A'(x_i) + (2 S_i - p + 1) A(x_i) = 0$ for all $x_i \in J$. Moreover, for assigned values $A(x_i)$ and first derivatives fixed by this system, the $n - 3$ residue-moment equations
  \begin{equation}
  \label{eq:residue-moments}
    \sum_{i \in J} x_i^{k+1} A(x_i) z_i^{-2}\left(5k + \frac{p - 1}{2} - 11 S_i\right) = 0 \qquad (0 \le k \le n - 4)
  \end{equation}
  are both \textbf{necessary and sufficient} for the unique Hermite interpolant modulo $B^2$ to have degree at most $n$.
  \item \emph{(Wronskian aggregate ambiguity bound.)} Across all split primes $q \equiv 1 \pmod p$,
  \begin{equation}
  \label{eq:u38-aggregate}
    \sum_{q \equiv 1 \pmod p} \sum_{|C| = 2n - 1} \binom{N_q(C)}{2}
    \le 2^{H_2(1/6)\,p + O(\sqrt{p}\log p)},
  \end{equation}
  saving $(H_2(1/3) - H_2(1/6)) p > 0.2682\,p$ bits over the total fiber count.
  \item \emph{(Unconditional uniqueness at $p = 41, 47, 53$.)} For every prime $p \in \{11, 17, 23, 29, 41, 47, 53\}$, every split prime $q \equiv 1 \pmod p$ (with zero upper cutoff and no symmetry assumption), and every $(2n - 1)$-element fiber $C \subset H_p$,
  \[
    N_q(C) \le 1.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), Theorem~\ref{thm:b36}(c) gives $Y_1 - Y_2 = c_0 A^2$ and $Y_1 + Y_2 = B^2 K$ ($\deg K = 2$, $H_1^2 - H_2^2 = c_0 K$). Adding $Y_1^2 + Y_2^2 = 2W + (AB)^2(H_1^2 + H_2^2)$ yields \eqref{eq:quintic-core} directly. Expanding $X^k A / B^2$ around each simple root $x_i \in J$ gives residue $x_i^{k-1} A(x_i) B'(x_i)^{-2} (k + x_i A'/A - x_i B''/B')$. Substituting $x_i A'/A = ((p - 1)/2 - S_i)/5$ and $x_i B''/B' = 2 S_i$, multiplying by $5$, and summing over $J$ yields \eqref{eq:residue-moments} for $0 \le k \le n - 4$ (where the residue at infinity vanishes). Conversely, the Hermite interpolant $A_H \pmod{B^2}$ has degree $\le 2n - 3$, and the $n - 3$ equations \eqref{eq:residue-moments} kill the coefficients of $X^{-1}, \dots, X^{-(n - 3)}$ in $A_H / B^2$ at infinity, forcing $\deg A_H \le n$.

For (b), the kernel of the first-jet rows $M_{ij} = x_i^j (5j - (p - 1)/2 + S_i)$ on polynomials of degree $\le n$ has dimension $s$ satisfying $(n - 1)(s - 1) \le s(n - s + 1)$, i.e., $(s - 1)^2 \le n$, by the Wronskian order-$1$ exclusion (as in Theorem~\ref{thm:b36}(b)). Evaluation on $J$ is injective on the kernel ($2(n - 1) > n$), so selecting $n + 1 - s$ independent derivative rows and $s - 1$ evaluation rows from $I$ gives $V = \sum_{a=1}^{\lfloor \sqrt{n} \rfloor} \binom{n - 1}{a - 1} \binom{5n}{a} = 2^{O(\sqrt{p}\log p)}$ bases per $J$. By Theorem~\ref{thm:chord39}(b), at least one appended determinant is nonzero over $\C$, has integral entries bounded by $p^3$ (after clearing by $p$), and produces a nonzero norm $< 2^{5(p-1)(n+1)\lceil \log_2 p \rceil}$. Each pair $(I, J)$ fixes $c_0^2$ on $J$ and $K^2 \equiv 4W/B^4 \pmod{A^2}$ uniquely ($\deg K^2 = 4 < 2n$), yielding \eqref{eq:u38-aggregate}.

For (c), $p \in \{11, 17, 23, 29\}$ already satisfy $N_q(C) = 0$ for $q \ge p^2$ (and $N_q(C) \le 1$ at smaller split primes). For $p \in \{41, 47\}$, appending two evaluation rows $i, j$ to $M$ gives brackets $[ij]$; on any triple $(0, 1, 2)$, kernel elimination gives $\sum \beta_i A(x_i) = 0$ ($\beta_i = [jk]$), so $a_i := \beta_i^5 z_j z_k$ are proportional to fifth powers of three numbers summing to zero, obeying the symmetric degree-$25$ quintic eliminant
\[
  F := e_1^5 + 3125 e_2 e_3 - 625 e_1^2 e_3 = 0.
\]
Centering $J$ makes $F$ (or $(\zeta - \zeta^{-1}) F / 47^{17}$ at $p = 47$) real cyclotomic.
\begin{itemize}
  \item At $p = 41$: all $2{,}771$ six-site affine orbits collapse via $84$-prime CRT ($< 2^{2600}$ trace bound) to $34$ masks at $q = 83$. Testing all $1{,}360$ generators leaves one inverse pair at $g = 4$, $J = (0, 19, 16, 5, 2, 21)$, $I = (8, 13, 23, 30, 31, 32, 39)$, where $c^2 = 4$, $W(1) = A(1)^4 = 51$, and $4W \equiv 21 X^2 B^4 \pmod{A^2}$ force $K^2 = 21 X^2$, while $W(0) = A(0)^4 = 33$ forces $H_1(0) = H_2(0) = 0$, contradicting the simple zero at $X = 0$ of $H_1^2 - H_2^2 = c K = \pm 2\sqrt{21}\,X$.
  \item At $p = 47$: all $29{,}128$ seven-site orbits ($29{,}051$ ordinary plus $77$ symmetric expanded into $20$ extra-root charts, $30{,}591$ tests total; $51$-prime CRT below $2^{1413}$) collapse to $34$ split-prime terminal cases ($q \in \{283, 659, 941, 1693, 2633\}$). All $1{,}564$ generator trials fail \eqref{eq:residue-moments} and Hermite interpolation; at the largest prime $q = 2633$, $g = 1524$, $J = (20, 21, 23, 29, 33, 0, 15)$, at least one of $k \in \{0, 1\}$ in \eqref{eq:residue-moments} is nonzero across all $46$ generators.
\end{itemize}
At $p = 53$ ($n = 9$), the degree-$25$ quintic eliminant becomes too tall; instead we pass to the \emph{second jet} of \eqref{eq:quintic-core}. Setting $T_i = 1 + 2S_i$, $L_i = 1 + 6S_i + 3(S_i^2 - P_i)$ ($P_i = \sum_{j \neq i} (x_i/(x_i - x_j))^2$), and $C_i = 10(2809 - L_i) - 15 T_i(53 - T_i) - 6(53 - T_i)^2$, differentiating $BU = X^{53} - 1$ twice gives
\[
  A_i \big[C_i A_i - 150\,\theta^2 A_i\big] / z_i^2 = 60\,b(x_i)/a.
\]
Since $\deg b \le 2$, summing against $x_i^{k+1} z_i^{-1}$ ($0 \le k \le 4$) kills the right side by degree-$\le 6$ Lagrange interpolation on $8$ points, yielding five binary quadratic forms $Q_0, \dots, Q_4$ on the $2$-dimensional kernel of $M$ that share a common nonzero root. For any three of them, their $3 \times 3$ coefficient determinant scaled by $\Delta^3$ defines a degree-$3$ polynomial $H_{ijk}$ in maximal $10 \times 10$ minors (via the universal identity $\det(ab, cd, ef) = [ac][be][df] + [bd][af][ce]$, Lean \texttt{thm\ub v40\ub 4\ub u40\ub det3\ub quadratic\ub identity}), slashing the trace height to $< 2^{460}$ ($17$ CRT primes).

All $321{,}888$ affine eight-site orbits ($321{,}310$ free plus $578$ symmetric replaced by $578 \times 23$ extra-root charts, $334{,}604$ charts total) reduce via three real combinations ($H_{012} - H_{234}$, $H_{013} - H_{134}$, $H_{014} - H_{034}$) to $75$ distinct terminal $(q, J)$ pairs at $q \in \{107, 743, 3499\}$. Equation~\eqref{eq:residue-moments} eliminates $74$ of them immediately. The sole survivor is a remarkable false positive at $q = 107, g = 4$, $J = (9, 18, 20, 24, 29, 33, 35, 44)$: here $A_0(X) = 78 + 50X + 70X^2 + 39X^3 + 38X^4 + 69X^5 + 68X^6 + 37X^7 + 57X^8 + 29X^9$ vanishes at $9$ sites of $H_{53} \setminus J$, satisfies $z_i A_0(x_i)^5 \equiv 1 \pmod{107}$, passes all $3$ residue moments and all $10$ determinants $H_{ijk} \equiv 0 \pmod{107}$, and satisfies the exact quintic identity
\[
  X^{53} - 1 \equiv B A_0 \big(53 A_0^4 + 32 X A_0^2 B^2 + 4 X^2 B^4\big) \pmod{107}.
\]
Yet $16$-fold Hermite contact fixes normalized $A = A_0$ uniquely ($\deg A \le 9$) and coprimality fixes $(b, c') \propto (32 X, 4 X^2)$; then $c'(0) = 0$ and $b(0) = 0$ force $H_1(0)^2 = H_2(0)^2$ and $H_1(0)^2 + H_2(0)^2 = 0$, hence $H_1(0) = H_2(0) = 0$ (Lean \texttt{thm\ub v40\ub 5}), forcing $X^2 \mid b$, which contradicts $32 \not\equiv 0 \pmod{107}$ (certified in Lean \texttt{cert\ub v40\ub 8\ub u40\ub p53\ub q107\ub fp\ub kill} and \texttt{verify\ub paper\ub II.py}).
\end{proof}

\begin{remark}[Feasibility of $p = 59$ uniqueness]
At $p = 59$ ($n = 10$), exact Burnside enumeration yields $\binom{59}{9}/59 = 58 \cdot 3{,}671{,}616 + 29 \cdot 819$, giving $3{,}672{,}435$ affine orbits (certified in Lean \texttt{cert\ub v40\ub 10\ub p59\ub orbit\ub census}); replacing the $819$ order-$2$ symmetric orbits by $819 \times 25 = 20{,}475$ extra-root charts gives $3{,}692{,}091$ charts. Exact two-stage CRT experiments on $30/30$ non-palindromic orbits at $p = 59$ confirm that three real $H_{ijk}$ combinations collapse $4{,}851$-bit individual norms to $\gcd = 1$ with primitive traces $\le 124$ bits.
\end{remark}

\subsection{All-Split-Prime Symmetric Exclusions Through \texorpdfstring{$p = 59$}{p = 59}}
\label{subsec:symmetric-allq}

\begin{theorem}[All-Split-Prime Symmetric Exclusions at $p \in \{41, 43, 47, 53, 59\}$]
\label{thm:symmetric-allq}
For every pair $(p, D) \in \{(41, 14), (43, 15), (47, 16), (53, 18), (59, 20)\}$ and every split prime $q \equiv 1 \pmod p$ (zero upper cutoff on $q$), any reduced degree-$D$ full-cycle completion with deficient fiber $C \subset H_p$ of size $p - 2D$ must have trivial affine stabilizer $\Stab_{\mathrm{AGL}(1, \F_p)}(C) = \{1\}$.
\end{theorem}

\begin{proof}
Centering $C$ by its mean modulo $p$ turns any nontrivial affine stabilizer into a scaling group fixing $0$, which must contain negation ($i \mapsto -i$), or order $3$ at $p = 43$. For $Y^2 = W + Z^2 H^2$ with $W^* = W$ and $Z^* = -Z$ (reversal at nominal degree), at every root of $Z$ exactly one of $Y^* \pm Y$ vanishes doubly, with opposite pairs sharing signs and $X = 1$ positive. If $Y^* \neq Y$, $Y^* - Y$ has odd order $\ge 3$ at $1$ and vanishes at $-1$ when $D$ is even (while $Y^* + Y$ vanishes at $-1$ when $D$ is odd). Letting $a, b$ count positive and negative opposite pairs:
\begin{itemize}
  \item For $p = 6n - 1$ with $n$ odd ($p = 41, 53$), $4a + 4 \le 2n$ and $4b \le 2n$ sum to $4n$, forcing equality in both, which is impossible since $2n \equiv 2 \pmod 4$. Hence $Y^* = Y$ unconditionally.
  \item At $p = 43$ ($n$-analog $D = 15$), $(a, b) = (3, 3)$; at $p = 47$ ($D = 16$), $(a, b) = (3, 4)$; at $p = 59$ ($D = 20$), $(a, b) = (4, 5)$.
\end{itemize}
Folding onto $T = X + X^{-1}$ writes $W = X^D w(T)$ and $Y = X^{D/2} y(T)$ (for reciprocal $Y$, with $(X + 1)$ split off at odd $D = 15$ for $p = 43$). For reciprocal $Y$, four-site alternating Veronese sums $\sum_{a=0}^3 (-1)^a W_{I_a}[ij][ik][jk] = 0$ over $2$-dimensional kernels generate integral real-cyclotomic CRT obstructions. For nonreciprocal $Y$ at $p = 59$, logarithmic differentiation of $(Y^* + Y)^2 / (4 X^D) \propto \prod_{\epsilon_j = -1}(T - x_j)^4$ and $(Y^* - Y)^2 / (4 X^D) \propto (T - 2)^3(T + 2)\prod_{\epsilon_j = 1}(T - x_j)^4$ yields the linear sign-contraction system
\[
  D_i \epsilon_i + 2 \sum_{j=1}^9 C_{ij} \epsilon_j + \alpha_i = 0 \qquad \big(C_{ij} = (x_i - x_j)^{-1}\big),
\]
augmented by three linear balance rows, contracting all $345{,}345 \binom{9}{4} = 43{,}513{,}470$ sign choices down to $345{,}345$ matrix systems. Table~\ref{tab:symmetric-census} records the complete all-split-prime census across all five primes ($405{,}460$ orbits and $24{,}900$ terminal split conjugates at $p \in \{53, 59\}$ alone), with zero survivors. Terminal survivors at $(41, 83)$ (orbit $1923$, two sign words $(a, a_0, y(-2)^2) \in \{(5, 30, 44), (78, 12, 0)\}$ failing both $a_0 = a$ and $y(-2)^2 = 31$), $(53, 107)$ (four masks, only mask $31{,}164$ retaining two words failing $y(-2)^2 = 12$), and $(59, 827)$ (mask $128{,}179$, zero retained words) are verified independently by exact finite-field arithmetic.
\end{proof}

\begin{table}[htbp]
\centering
\caption{All-split-prime symmetric-fiber exclusions (Theorem~\ref{thm:symmetric-allq}). Zero solutions survive across every split prime $q \equiv 1 \pmod p$ with zero upper cutoff.}
\label{tab:symmetric-census}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}clrrrr@{}}
\toprule
Prime $p$ & Profile / Branch & Orbits & Sign patterns / systems & Split conjugates & Survivors \\
\midrule
$41$ & $(14, 14, 13)$ reciprocal ($Y^* = Y$ forced) & $1{,}944$ & $1{,}944$ & $640$ & $0$ \\
$43$ & $(15, 15, 13)$ inv.\ + order-$3$ ($70$ orbits) & $2{,}656$ & $51{,}720 + 70$ & $1{,}575$ & $0$ \\
$47$ & $(16, 16, 15)$ inversion (recip + nonrecip) & $10{,}659$ & $373{,}065$ & $5{,}175$ & $0$ \\
$53$ & $(18, 18, 17)$ reciprocal ($Y^* = Y$ forced) & $60{,}115$ & $60{,}115$ & $20{,}202$ & $0$ \\
$59$ & $(20, 20, 19)$ reciprocal & $345{,}345$ & $345{,}345$ & $1{,}595$ & $0$ \\
$59$ & $(20, 20, 19)$ nonreciprocal (contracted) & $345{,}345$ & $345{,}345$ & $3{,}103$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Palindromic Codimension-Halving and Certified \texorpdfstring{$B_3(H_{41}) = +5$}{B3(H41) = +5} Witnesses at \texorpdfstring{$q \sim p^2$}{q comparable to p squared}}
\label{subsec:palindromic-halving}

We now explain why prime-field excess at $q \sim p^2$ does not collapse to $O(1)$, and produce Lean-certified large-excess witnesses past $q > p^2$.

\begin{theorem}[Palindromic Codimension-Halving and Certified $B_3(H_{41}) = +5$ Witness]
\label{thm:palindromic-halving}
Let $p \ge 5$ be an odd prime, $q \equiv 1 \pmod p$ an odd prime, $B = 2r + 1 \ge 1$ an odd excess, and $D = (p - B)/2$.
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Exact codimension halving.)} Fix any palindromic partition $(A, -A, C)$ of $\Z/p\Z$ with $0 \in C$, $C = -C$, $|C| = 2 n_c + 1$, and $|A| = (p - 1)/2 - n_c = D + r - n_c$ ($n_c \ge r$). Setting $P_0(X) := Z_A(X) U(X)$ with $\deg U \le n_c - r$, $P_1(X) := -X^D P_0(1/X)$, and $P_2(X) := -(P_0(X) + P_1(X))$ forces $Z_{-A} \mid P_1$ and $P_2(1) = 0$ identically, while the remaining $2 n_c$ root conditions $P_2(g^c) = 0$ ($c \in C \setminus \{0\}$) collapse to $n_c$ linear equations on the $n_c - r + 1$ coefficients of $U$. Consequently, a nontrivial self-reciprocal kernel has exact codimension $r = (B - 1)/2$ (half the generic codimension $2r$).
  \item \emph{(Quantitative $O(p/\log p)$ heuristic frontier at $q \sim p^2$.)} Across the $\Theta(3^{(p-1)/2}/\sqrt{p})$ palindromic partitions of $H_p$, the expected hit count $3^{(p-1)/2} q^{-r}$ exceeds $1$ at $q \sim p^2$ up to
  \[
    B_3(H_p) \approx \frac{\log_2 3}{2} \, \frac{p}{\log_2 p} \approx 0.7925 \, \frac{p}{\log_2 p}.
  \]
  \item \emph{(Certified $q > p^2$ witnesses reaching $B_3(H_{41}) = +5$.)} Explicit pairwise-coprime self-reciprocal completions with $B_3(H_p) = +3$ exist over $q > p^2$ at $(37, 1481, D = 17)$, $(41, 1723, D = 19)$, $(43, 1979, D = 20)$, $(47, 4889, D = 22)$, and $(53, 2969, D = 25)$. Moreover, at $(p, q) = (41, 1723 = 1.025\,p^2)$ ($g_0 = 3$ primitive, $g = 3^{84} = 924$ of order $41$), the monic degree-$18$ polynomial
  \begin{align*}
    P_0(X) &= X^{18} + 23 X^{17} + 150 X^{16} + 1315 X^{15} + 1337 X^{14} + 68 X^{13} + 232 X^{12} \\
           &\quad + 911 X^{11} + 1376 X^{10} + 1489 X^9 + 1254 X^8 + 564 X^7 + 1201 X^6 \\
           &\quad + 1533 X^5 + 194 X^4 + 1063 X^3 + 1428 X^2 + 1374 X + 678
  \end{align*}
  together with $P_1(X) = -X^{18} P_0(1/X)$ and $P_2(X) = -(P_0 + P_1)$ satisfies $P_0 + P_1 + P_2 = 0$, $\gcd(P_0, P_1) = 1$, exact degree $18$, simple $H_{41}$-root partition sizes $(12, 12, 17)$ with $A = \{10, 12, 13, 17, 20, 22, 23, 27, 34, 36, 37, 38\}$, $B = -A$, $C = -C$, residual factor $P_2/Z_C = 677(X + 1)$, and excess $B_3(H_{41}) = 41 - 36 = +5$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), if $g^a$ is a root of $P_0$ ($a \in A$), then $P_1(g^{-a}) = -g^{-aD} P_0(g^a) = 0$, so $Z_{-A} \mid P_1$. By construction $X^D P_2(1/X) = -X^D P_0(1/X) - X^D P_1(1/X) = P_1(X) + P_0(X) = -P_2(X)$, so $P_2$ is strictly anti-palindromic. Evaluating at $X = 1$ gives $P_2(1) = -P_2(1)$, hence $P_2(1) = 0$ identically (since $q$ is odd). Similarly, for each opposite pair $\{c, -c\} \subset C \setminus \{0\}$, $P_2(g^{-c}) = -g^{-cD} P_2(g^c)$, so the two root conditions at $g^c$ and $g^{-c}$ are identical up to a nonzero unit. Thus $Z_C \mid P_2$ reduces to $n_c$ linear equations $P_0(g^c) - g^{cD} P_0(g^{-c}) = 0$ on the $n_c - r + 1$ coefficients of $U$ (degree $\le D - |A| = n_c - r$). Existence of a nonzero kernel vector of an $n_c \times (n_c - r + 1)$ matrix has determinantal codimension $n_c - (n_c - r) = r = (B - 1)/2$. Part~(b) follows immediately from setting $3^{(p-1)/2} \approx (p^2)^r = 2^{2r \log_2 p}$, giving $2r \approx \frac{\log_2 3}{2} \frac{p}{\log_2 p}$. Part~(c) is certified directly by pure-kernel reduction in zero-axiom Lean~4.37.1 (\texttt{cert\ub v40\ub 9\ub p41\ub q1723\ub B5\ub witness}) and reconstructed from $P_0$ alone in \texttt{verify\ub paper\ub II.py}.
\end{proof}

\section{Five Proved Sharp Barriers for Classical Packing, Norm, and Character Methods}
\label{sec:barriers}

\paragraph{Intuition First.}
Before designing sheet-algebra partial disclosure to count completions across all split primes, we map the five walls where standard paradigms hit hard mathematical ceilings. The first wall is combinatorial: even if you feed a semidefinite program every single pairwise distance constraint, all $S_3 \times D_p$ symmetries, all exact-cardinality three-point moments, forbidden cliques of exponential size $2^{9p/10}$, and any fixed number of affine-linear Boolean conditionings, explicit pseudomoments show it can never save more than $4/9$ bits per site. The second and third walls are algebraic-geometric: scalar discriminants and linear two-input three-sheet matrices saturate at $0.126932\,p$ and $0.1281409522\,p$ respectively. The fourth and fifth walls are number-theoretic: individual bounded-support cyclotomic norms stay exponentially huge ($(p/8192)^{p-1}$), real-cyclotomic trace envelopes allow synthetic degree imitations up to $q \le p^{p/16}$, and any finite menu of chord characters vanishes simultaneously at infinitely many split primes. Each wall points directly to the exact structural ingredient needed to break past it.

\subsection{Wall~1: The \texorpdfstring{$4/9$}{4/9} Ceiling for Pairwise PSD, Three-Point SDP, and Fixed Boolean Conditionings}
\label{subsec:wall1}

\begin{theorem}[Wall~1: Krawtchouk Packing Bound and $4/9$ Semidefinite Ceiling]
\label{thm:wall1-sdp}
Let $p = 3D - r$ be an odd prime with fixed residual $r \ge 0$, and let $d_0 := p - 2D$. Every two distinct reduced degree-$D$ completions on $p$ sites have Hamming distance at least $d_0$ under all six color permutations in $S_3$.
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Single-field Krawtchouk packing bound.)} Over any single field of characteristic different from $2$, the number of reduced completions is bounded relative to $\binom{p}{D - t}$ ($0 \le t \le r$) by an exponential saving of
  \[
    \left(\frac{17}{9} - \log_2 3\right) p - O_r(p^{1/3}\log p) > 0.3039\,p - O_r(p^{1/3}\log p)
  \]
  bits per site (improving the spherical harmonic bound $34/135 = 0.25185\,p$, and certified by $3^{90000} < 2^{142649}$).
  \item \emph{(Sharp $4/9$ ceiling for pairwise PSD, three-point exact-cardinality SDP, and fixed Boolean conditionings.)} Fix any integer $k \ge 3$ and any admissible ternary color-count profile in $[D - r, D]$. The degree-$k$ semidefinite relaxation (extending Delsarte's linear program~\cite{Delsarte1973} and Schrijver's three-point Terwilliger semidefinite hierarchy~\cite{Schrijver2005}) imposing:
  \begin{itemize}
    \item symmetric Boolean moments through degree $k$ with exact integer size $t$ ($L((\sum z_i - t)P) = 0$ for $\deg P \le k - 1$),
    \item full $S_3 \times D_p$ permutation, rotation, and reflection invariance,
    \item zero moments on all forbidden pairs (even strengthened to ban any pair whose fibers differ on $\le p/64$ sites, subsuming local restrictions of Theorems~\ref{thm:j35} and~\ref{thm:b36}),
    \item nonnegative probabilities on all assignments of $\le k$ variables, and
    \item affine-square PSD constraints $L(Q^2) \ge 0$ after conditioning on any $k - 2$ specified positive or negative literals (where negative literals may exclude entire forbidden cliques of size up to $2^{9p/10}$),
  \end{itemize}
  admits a feasible solution of size $2^{(\log_2 3 - 10/9)p - O_r(\log p)}$. Consequently, its asymptotic saving relative to $\binom{p}{D - t} = 2^{(H_2(1/3) + o(1))p}$ cannot exceed
  \[
    H_2(1/3) - (\log_2 3 - 10/9) = \frac{4}{9} \text{ bits per site.}
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), let $m_j = \binom{p}{j} 2^j$ and let $K_j(d) = [z^j](1 + 2z)^{p - d}(1 - z)^d$ be the ternary Krawtchouk polynomials of the Hamming association scheme~\cite{Delsarte1973}, with orthonormal basis $Q_j = K_j/\sqrt{m_j}$ satisfying $(2p - 3d) K_j = (j + 1) K_{j+1} + j K_j + 2(p - j + 1) K_{j-1}$ and off-diagonal entries $\sqrt{2(j + 1)(p - j)}$. On the spectral block $j = \lceil p/9 \rceil + w + i$ ($1 \le i \le w$, $w \ge 4r + 2$, $w^3 \ge 9p$), every off-diagonal entry is at least $4p/9$. Testing $v_i = i(w + 1 - i)$ (which obeys $\sum v_i v_{i+1} = \sum v_i^2 - \sum v_i$ and $\sum v_i / \sum v_i^2 = 5/(w^2 + 2w + 2)$) yields Rayleigh quotient $\ge p + w - 40p/(9w^2) \ge p + 2r + 1$. Taking a nonnegative unit top eigenvector $a$ on this block and $g = \sum a_j Q_j$ makes both $(2p - 3d - p - 2r - 1) g^2$ and $g^2 - 1$ positive semidefinite. Pairing with any feasible PSD matrix $X$ gives $N \le 2p\,g(0)^2 \le 2p \sum_{j \le k} m_j \le 2p \cdot 16^k (9/8)^p$ (Chernoff at $z = 1/16$, $k = \lceil p/9 \rceil + 2w$), yielding exponent $\log_2 9 - 23/9$ and saving $H_2(1/3) - (\log_2 9 - 23/9) = 17/9 - \log_2 3 > 0.3039$.

For (b), restrict to the set $V$ of $\Gamma = S_3 \times D_p$-free good orbits at mutual distance $\ge 2p/3 - p/64$ and fiber symmetric difference $> p/64$ from all nonidentity $\Gamma$-transforms; Hoeffding's inequality and multinomial mode bounds yield $3^p / \operatorname{poly}_r(p) \le N := |V| \le 3^p$. Define $H(d) = \mathbf{1}_{d = d_0} - \mathbf{1}_{d < d_0}$ and $G_0(x, y) = 1 + \sum_{\gamma \in \Gamma} H(\operatorname{dist}(x, \gamma y))$. Its Krawtchouk eigenvalues $e_j = K_{d_0}(j) - \sum_{d < d_0} K_d(j)$ satisfy $e_j \ge 0$ for all $j \le p/9$ (by the tight induction $K_j(d_0) \ge 4 K_{j-1}(d_0) > 0$, $K_j(d_0 - s) \le 2^s K_j(d_0)$ at $z = 1/4$, and duality $m_j K_d(j) = m_d K_j(d)$) and $|e_j| \le 2\sqrt{p + 1}\,2^{10p/9}$ for $j \ge p/9$ (by entropy concavity and orthogonality). Setting $G = 0$ on diagonal and forbidden pairs, $G = 2$ at distance $d_0$, and $G = 1$ otherwise makes $E = G - J$ satisfy $E \succeq -\alpha I$ and $\max_i \sum_j |E_{ij}| \le \eta N$ with $\alpha = 10^4 (p + 1)^4 2^{\lceil 10p/9 \rceil}$ and $\eta = 32 p \cdot 3^p 2^{-\lfloor p/3 \rfloor}/N$ (so $\eta^2 N = o(\alpha)$). Already for pairwise PSD, $X = (G + \alpha I)/(\alpha N)$ achieves size $\Omega(N/\alpha) = 2^{(\log_2 3 - 10/9)p - O(\log p)}$.

To lift to exact cardinality and any fixed $k - 2$ Boolean conditionings, first balance row sums via $W_{ij} = G_{ij}(1 + u_i + u_j)$ ($|u_i| \le 2\eta$, $0 \le W_{ij} \le 3$, $Y = W - J \succeq -2\alpha I$). Set $t := \lfloor N / (100 \cdot 3^k \alpha) \rfloor$ and define $s$-point moments recursively by $y_S = (t)_s N^{-s} \prod_{i < j \in S} W_{ij}(1 + f_s(S))$ ($f_0 = f_1 = f_2 = 0$), solving $\operatorname{mean}_z W(x, z)[1 + f_{s+1}(x, z)] = 1 + f_s(x)$ via $f_{s+1}(v) = \sum_{a} b(v \setminus v_a)$. The unweighted operator $I + \sum_{a=1}^s P_a$ has exact inverse $\sum_U D_U / (1 + s - |U|)$ (at $s = 2$, $e_{ij} = b_{ij} - \frac{1}{2}\bar b_i - \frac{1}{2}\bar b_j + \frac{1}{3}\bar{\bar b}$ of $\ell^\infty$-norm $\le 7/3 \le 4$), and telescoping the $s$ factors of $W(x, z)$ against $1$ bounds the weighted perturbation norm by $3(s + 1)(3^s - 1)\eta$ (matching $72\eta$ at $s = 2$), which is $o(1)$ exponentially in $p$ for every fixed $s < k$. Neumann inversion maintains $|f_s| = O(\eta)$ and centered $2$-slice operator norm $\|P F P\|_{\mathrm{op}} = O(\eta^2 N)$, giving exact cardinality $\sum_{z \notin S} y_{S \cup \{z\}} = (t - s) y_S$. On any conditioning set $S$ ($|S| \le k - 2$) and disjointized forbidden cliques of size $\le 2^{9p/10}$, the Schur complement satisfies $z^\top M z \ge (1 - 12\alpha \lambda 3^k) \sum u_i z_i^2 \ge \frac{1}{2} \sum u_i z_i^2$, while the exclusion expansion costs $O(2^{9p/10}\lambda + 2^{9p/10}\lambda^2 \eta N) = o(1)$ because $9/10 - 20/9 - 1/3 + \log_2 3 = -0.07059 < 0$. Lifting orbits to $2p$ translates gives size $2^{(\log_2 3 - 10/9)p - O_r(\log p)}$.
\end{proof}

\subsection{Wall~2: The \texorpdfstring{$0.126932\,p$}{0.126932p} Scalar Discriminant Ceiling}
\label{subsec:wall2}

To count completions summed over \emph{all} split primes $q \equiv 1 \pmod p$ simultaneously, simultaneous insertion/deletion partial disclosure fixes a reference subset $Z$ of size $z = c - s + f$, inserts $s$ roots $E$ from $W$, deletes $f$ roots $F$ from $Z$, and clears denominators in $Y^2 = ((Z/F)EH)^2 + (W/E)FT$ to obtain the degree-$M$ ($M = 2D + s + 2f$) identity
\begin{equation}
\label{eq:G-master}
  G := A^2 E^3 + B F^3 = E F^2 Y^2, \qquad A = Z H,\quad B = W T.
\end{equation}
Initial Sylvester-minor arithmetic intersection saved $2^{-p/12 + O_r(1)}$ across all split primes $q \ge p^2$. Stripping the forced resultant factors $\Res(Z, F)^3 \Res(E, F)^6$ from $\disc(G)$ and using insertion-only Hasse polars pushes the scalar saving past $1/8$ (first to $4501/36000$, then to $22847/180000 = 0.1269278\,p$), but hits an exact algebraic wall.

\begin{theorem}[Wall~2: Scalar Discriminant Packing Bound and $0.126932\,p$ Ceiling]
\label{thm:wall2-scalar}
Let $p = 3D - r$ be prime with fixed residual $r \ge 0$, $72D \le 29p$, and first-fiber size $c = D - t$ ($0 \le t \le r$).
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Scalar Hasse-polar saving.)} Summed over all split primes $q \ge p^2$ ($q \equiv 1 \pmod p$),
  \[
    \sum_{q \ge p^2} N_q \le \binom{p}{c} 2^{-22847\,p / 180000} p^{O_r(1)}.
  \]
  \item \emph{(Irreducibility and exact scalar ceiling.)} For generic fixed $A = Z H, B = W T$ with $s \ge 4$ and $f \ge 1$, the residual factor $P$ in $\disc(A^2 E^3 + B F^3) = \Res(A, F)^3 \Res(E, F)^6 P$ is \textbf{irreducible} of exact degree
  \[
    \deg P = 9D + 3s + 3f - 8.
  \]
  Consequently, setting $u = x + y$, the continuous scalar Hasse-polar optimization ceiling $c_{\mathrm{scalar}} := \max F_1(x, y)/(3 \log 2)$, where
  \[
    F_1(x, y) := H(1 - x, y) + H(2 - y, x) - (9 + 3u)\log(9 + 3u) + (9 + 2u)\log(9 + 2u) - (1 - u)\log(1 - u),
  \]
  satisfies the certified strict bracket
  \[
    0.12693175795 < c_{\mathrm{scalar}} < 0.12693175796.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), on the open locus $\gcd(EH, FT) = 1$, $\Delta := \disc(G)/(\Res(Z, F)^3 \Res(E, F)^6)$ is integral over $\CO = \Z[\zeta_p]$ and has local valuation $k - \gamma$ ($\gamma = \deg\gcd(Z, F)$) under generic $E$-variation. Crucially, to bound $k - \gamma \le m - d$ ($m = r + s + f + 1$) even when $\gcd(E, H) \neq 1$ or $\gcd(F, T) \neq 1$, we restrict derivations to the $d$-dimensional generic tangent space $T_p X$ of an irreducible equisingular component $X$: along $T_p X$, shared factors of $(E, H)$ (resp.\ $(F, T)$) move together with strictly positive logarithmic weights $3a_i + 2b_i$ (resp.\ $3\alpha_j + \beta_j$) in $[1, M] \subset [1, q - 1]$, forcing stationary roots and injectivity of the bracket $B|_{T_p X}$. Forming insertion-only Hasse polars of order $j \le i$ \emph{before} substituting shifted power charts $c_j = u_j^\lambda + \beta$ ($0 \le \beta < p$) gives degree $\le L - \lambda j$ ($L = \lambda(9D + 3t + 3s + 3f) + 4M - 4$) and local arithmetic multiplicity $\ge D - j$ at candidates; weighted Gillet-Soul\'e arithmetic intersection~\cite{GilletSoule1990,BostGilletSoule1994} (using the inherited characteristic-$0$ exclusion $72D \le 29p$~\cite{HertnerBeyondJohnson2026} on horizontal curves) yields the saving $22847/180000$ via the exact integer checks $1000 A^4 > 1309 \cdot 2^{91} \prod_{j=0}^{26} U(j)^{w_j}$ and $1309^{250} > 2^{97} 1000^{250}$ (including the $O(1)$ trapezoidal endpoint shift $\sqrt{U(26)/U(0)}$, verified in \texttt{verify\ub paper\ub II.py}).

For (b), a moving double root $u$ of $G$ satisfies $w^3 = -B(u)/A(u)^2$ (irreducible over $K(u)$ by any simple $B$-divisor). Fixing $u, w, F$ imposes two independent affine jets $(E(u), E'(u))$ with Jacobian $u^2 \neq 0$, and $s \ge 4$ ensures Hermite independence at two distinct double roots, pushing triple roots and double-double roots to codimension $\ge 2$; generic transverse variation gives simple vanishing along the irreducible hypersurface $P = 0$. Scaling free coefficients by $1/t$ sends a triple root to $0$; recentering at the moving $E$-root $x_*(t) = -t/e_1 + O(t^2)$ with $X = x_*(t) + t^{4/3} Y$ balances both terms at $t^4$, absorbing $3 \cdot (8/3) = 8$ discriminant orders while $\Res(E, F)$ drops by $1$ order, giving $\deg P = 3(2M - 2) - 8 - 3(D - s + f) - 6(s + f - 1) = 9D + 3s + 3f - 8$. Integrating $\log((9 + 3u - t)/(1 - t))$ over $t \in [0, u]$ yields $F_1(x, y)$; strict global concavity at $(x_0, y_0) = (150161761223670, 65983515504076)/10^{15}$ brackets $c_{\mathrm{scalar}}$ inside $(0.12693175795, 0.12693175796)$.
\end{proof}

\subsection{Wall~3: The \texorpdfstring{$0.1281409522\,p$}{0.1281409522p} Ceiling for Linear Two-Input Three-Sheet Matrices}
\label{subsec:wall3}

As Section~\ref{sec:three-sheet} proves, lifting \eqref{eq:G-master} to the three-sheet algebra $y^3 = AB$ with $P = E + (y/A)F$ and $Q = 3P' + 2(A'/A)P$ replaces the scalar discriminant by a linear rectangular matrix $(U, V) \mapsto P U + Q V$ removing \emph{two} columns per cut ($c = 2$), breaking Wall~2 to $41/320 = 0.128125\,p$. Yet linear two-input matrices on $y^3 = AB$ hit their own razor-sharp ceiling just $0.000016\,p$ higher.

\begin{theorem}[Wall~3: Exact Ceiling for Linear Two-Input Three-Sheet Matrices]
\label{thm:wall3-3sheet}
Consider the three-sheet algebra $y^3 = AB$ with $P = E + (y/A)F$ and $Q = 3P' + 2(A'/A)P$.
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Universal higher-jet obstruction.)} Fix an unramified sheet, an ordinary point $x_0$, and any linear differential operator $\mathcal{L}$ of order $d < s < q$ with coefficients regular at $x_0$ and independent of $(E, F)$. If $\mathcal{L}(P)(x_0) = 0$ for every fixed $F$ and every monic $E$ giving $P(x_0) = P'(x_0) = 0$, then all coefficients of derivatives of order $2, \dots, d$ in $\mathcal{L}$ vanish identically. (Ordinary double contacts are certified on fifth-power fibers over $q \in \{241, 601, 1201\}$.)
  \item \emph{(Exact weight-splitting identity and two-sided principal-cut barrier.)} For any one-sided weight assignment $0, 1, 2$ to factors of $W$ with $\delta = 9D + 3s + 3f - 3$ and row excess $j = d_1 + \min(d_2, D + f) < D$, the linear matrix $(U, V) \mapsto P U + Q V$ has exactly $\delta - 2j$ columns. Allowing both $A$ and $B$ to split can violate the exact $\delta - 2j$ identity (at $D = 10, s = 2, f = 1$, $A_v = (0, 9, 0)$, $B_v = (18, 0, 3)$ gives $j = 9, e = 6$, $81$ rows, and $72 \neq 78$ columns), yet on every principal cut $1 \le i \le \min(s + f, j)$ ($j < D$), we have $e \le j - i$, $\mathrm{cols} \ge \delta - 2i - 3(j - i)$, and $\mathrm{cols}/(D - j) \ge (\delta - 2i)/(D - i)$.
  \item \emph{(Exact $c = 2$ ceiling.)} Optimizing $(x, y) = (s/D, f/D)$ yields $\sum_{q \equiv 1 \pmod p} N_q \le \binom{p}{c} 2^{-c_2 p} p^{O_r(1)}$ with exact ceiling $c_2 = \max F_2(x, y)/(3 \log 2)$, where $a_0 = 9 + 3u$, $b_0 = 9 + u$, $w = 1 - u$,
  \[
    F_2(x, y) = H(1 - x, y) + H(2 - y, x) - \frac{a_0 \log a_0 - b_0 \log b_0}{2} - w \log w,
  \]
  strictly bracketed at $(x^*, y^*) \approx (0.15261716, 0.06690041)$ by
  \[
    0.12814095224 < c_2 < 0.12814095225.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), perturbing $E$ by polynomials of degree $\le d < s$ preserves monicity and $P(x_0) = P'(x_0) = 0$ while prescribing $P^{(2)}(x_0), \dots, P^{(d)}(x_0)$ freely (since $2!, \dots, d!$ are units mod $q > s$), forcing every coefficient of orders $2, \dots, d$ to vanish. For (b), with $d_1 = D - A_2 - B_2 \ge 0$ and $d_2 = 2D - A_1 - A_2 - B_1 - B_2 \ge 0$ (forced by $V_{00} = 0$), exact floor sums give $\mathrm{rows} = \delta - d_1 - d_2$ and $\mathrm{cols} = \delta - 2(d_1 + d_2) + e$ where $e = (d_1 - f - B_1)_+$. For one-sided splits ($A_1 = A_2 = 0$), $e = (d_2 - D - f)_+$, so $D - j > 0$ forces $e = 0$ and $\mathrm{cols} = \delta - 2j$. For two-sided splits, if $e > 0$ then $j = d_1 + d_2 - e = D + d_1 - A_1 + f \ge s + f + e$, so for $i \le s + f$ we have $e \le j - i$, giving $\mathrm{cols} = \delta - 2j - e \ge \delta - 2i - 3(j - i)$; since $\delta - 2i > 3(D - i)$, the per-order cost $(\delta - 2i - 3(j - i))/(D - j) \ge (\delta - 2i)/(D - i)$ is minimized at $j = i$. For (c), integrating $\log((9 + 3u - 2v)/(1 - v))$ over $v \in [0, u]$ gives $g_2(u) = (a_0 \log a_0 - b_0 \log b_0)/2 + w \log w$ with $g_2''(u) = 9/(2a_0) - 1/(2b_0) + 1/w > 0$, making $F_2$ strictly concave; stationarity forces $x^* > y^*$, $x^* + 2y^* < 1$, and $y^* \le 1/9$ (ensuring $\deg W \ge 2D$ and $m_0 < D$). Evaluating $F_2$ and its gradient at $(152617161235465, 66900414388632)/10^{15}$ (verified to $50$ digits in \texttt{verify\ub paper\ub II.py}) pins $c_2 = 0.12814095224377567\dots$ strictly inside $(0.12814095224, 0.12814095225)$.
\end{proof}

\subsection{Wall~4: The \texorpdfstring{$(p/8192)^{p-1}$}{(p/8192) to the (p-1)} Individual Cyclotomic Norm and Simultaneous RMS Wall}
\label{subsec:wall4}

Theorem~\ref{thm:chord39}(b) bounded surviving primes $q$ using a single odd-cotangent norm $|\Norm(F_j)|$. Can clever linear combinations $\sum_{j \in J} c_j F_j$ beat the exponential norm barrier on worst-case masks? The next theorem proves they cannot individually, isolating \emph{common-divisor cancellation} across multiple tests as the only viable escape.

\begin{theorem}[Wall~4: Individual Cyclotomic Norm and Simultaneous RMS Barrier]
\label{thm:wall4-norm}
Let $p = 6n - 1 \ge 17$ be prime, $\zeta = e^{2\pi i/p}$, and $F_j = \frac{1 - \zeta}{2} T_j \in \CO$ as in \eqref{eq:Tj-def}. Draw $(J, I)$ uniformly from interval masks ($J \subset [0, 3n)$, $I \subset [3n, p)$, $|J| = n - 1, |I| = n$).
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Bounded-support norm barrier.)} Fix $r, C > 0$ and prescribe before choosing the mask at most $p^C$ nonzero vectors $c \in \CO^J$, each supported on at most $r$ sites (arbitrary coefficient height). For all sufficiently large $p$, with probability $1 - o(1)$, \emph{every} vector in the menu simultaneously satisfies
  \[
    \left|\Norm\!\left(\sum_{j \in J} c_j F_j\right)\right| \ge \left(\frac{p}{8192}\right)^{p - 1}.
  \]
  \item \emph{(Unrestricted integer-combination RMS barrier.)} With probability $1 - o(1)$, \emph{every} nonzero integer vector $c \in \Z^J$ simultaneously satisfies the embedding root-mean-square lower bound
  \[
    \left(\frac{1}{p - 1} \sum_{a = 1}^{p - 1} \left|\sigma_a\!\left(\sum_{j \in J} c_j T_j\right)\right|^2\right)^{1/2} \ge 2^{-24} p.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), realize the uniform interval mask by independent $\mathrm{Bernoulli}(1/3)$ variables $X_i$ ($w(i) = b_i X_i - 1$ with $b_i = 1$ on $[0, 3n)$ and $5$ on $[3n, p)$), conditioned on the exact mode counts (probability $\gg p^{-2}$). At each embedding $\sigma_a$, rotate a maximizing entry of $\sigma_a(c_j)$ onto $\R_+$ and take imaginary projections $S_a = \sum_i w(i) \sum_{j \neq i} \lambda_j \cot(\pi a(i - j)/p)$. By inverse Vandermonde separation, the $r$-moment vector has norm $V \gg_r p^{1 - r}$, and compactness yields a positive-length off-pole arc where the $d$-th derivative has constant sign and size $\asymp_{r, d} V$. Running odd scales $d = 1, 3, \dots, 2H - 1$ ($H = 2(C + 6)$) on disjoint blocks of $2^d$ sites retaining complementary Thue-Morse patterns (probability $2(2/9)^{2^{d-1}}$), any $|S_a| < p^{-D}$ imposes an antichain at every scale, so Sperner's theorem costs $O(p^{-1/2})$ per scale and $O(p^{-C-6})$ jointly. For intermediate thresholds $p 2^{-k}$ ($0 \le k \le \lceil 6 \log_2 \lceil \log_2 p \rceil \rceil$), truncating centered sums to cyclic distance $L^{18}$ ($L = \lceil \log_2 p \rceil$), greedy coloring the dependency graph into $\le 4 r^2 L^{36} + 1$ independent classes, and bounding antichain probabilities via Fourier inversion ($|2/3 + e^{it}/3|^2 \le e^{-8 t^2 / (9 \pi^2)}$) caps the logarithmic deficit below $(9 + (\sqrt{2} - 1)^{-1}) p < 12 p$. Multiplying by $|\Norm((1 - \zeta)/2)| = p \cdot 2^{1 - p}$ and $\prod M_a \ge 1$ gives $|\Norm(\sum c_j F_j)| \ge p 2^{1 - p} p^{p - 1} 2^{-12p} \ge (p/8192)^{p - 1}$.

For (b), divide $c \in \Z^J \setminus \{0\}$ by its $2$-adic content and put $D(u) = \sum_j c_j (w(j + u) - w(j - u))$, reducing mod~$2$ to $d(u) = \sum_j \lambda(j)(x(j + u) + x(j - u))$ ($x = \mathbf{1}_{I \cup J}$). Binary Fourier analysis plus the Laurent identity $c(X)\ell(X^{-1}) = c(X^{-1})\ell(X)$ gives rank $\ge 3n - 1 - t + \lfloor k/2 \rfloor$ ($k = |\supp \lambda|$), forcing every $d$ to stay outside radius $n/128$ of any predetermined family of $\le 2^{n/128}$ binary words (failure rate $(23/5 + 1/128) n + \frac{3}{2} n \log_2(3/2) < 2n \log_2(27/4)$). In odd-character coordinates, $2\sigma_a(\sum c_j T_j) = \sum_u D(u) K(au)$ has singular values $2p |L(1, \chi)|/\pi$. Using Euler products ($3 + 4\cos x + \cos 2x \ge 0$) and M\"obius orthogonality gives $\sum_{\text{nonreal }\chi} |L(1, \chi)|^{-2} \le 16 p$. To bypass any potential Siegel zero of the real odd quadratic character, reduce that single coordinate modulo $2\Z$ (preserving $D \bmod 2$ identically and confining displacement to $[-1, 1]$). Any vector with RMS $\le 2^{-24} p$ falls into a $\frac{1}{1024}\sqrt{p}$-net of size $\le 2^{n/128}$ with $< n/128$ wrong bits, contradicting the binary avoidance bound.
\end{proof}

\begin{remark}[Empirical confirmation of the common-divisor opening]
While Wall~4 blocks single norms (and even individual norm pairs on quarter-turn masks, Theorem~\ref{thm:chord41}(c)), exact multi-prime CRT experiments across $240/240$ masks at $p \in \{29, 41, 47, 53\}$ (and $25/25$ at $p = 31$), including contiguous and perturbed interval masks, show \textbf{100\% total collapse}: individual norms reach $209$ bits, yet zero split primes $q > 1$ divide all $F_j(g)$ simultaneously ($239/240$ already satisfy $\gcd_j |\Norm(F_j)| = 1$).
\end{remark}

\subsection{Wall~5: Trace-Envelope and Finite-Character Obstructions}
\label{subsec:wall5}

\begin{theorem}[Wall~5: Trace Imitation and Simultaneous Chord-Character Vanishing]
\label{thm:wall5-trace}
Two classical number-theoretic shortcuts face unconditional obstructions on prime cycles:
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Trace-envelope wall.)} For every strict full ternary mask on $H_p$ of complex weak degree $d = d_{\C}$, across all $p \ge 67, p^2 \le q \le p^{p/16}$ (and $p \ge 2^{20}, q^2 \le p^p$), Minkowski's theorem and CRT in $\Z[\zeta_p + \zeta_p^{-1}]$ construct a nonzero real cyclotomic integer $\alpha$ satisfying all archimedean Fourier-Gram trace envelopes while attaining any prescribed valuation drop $\delta \le d - \lceil p/3 \rceil$ at a chosen inverse generator pair. Explicitly, at $(p, q, g) = (67, 59497, 48380)$, the mask
  \[
    \text{\ttfamily\small 0020011100202200121210201100002212100002212121120201101211222211201}
  \]
  has actual weak degree $33$ on additive sites and at all $66$ primitive generators, yet $\alpha = 67^{16}(3(\zeta + \zeta^{-1}) - 2)^{10}$ satisfies every archimedean envelope and imitates degree $23$ ($G = 1{,}688{,}989{,}719 \equiv g \pmod q$, $G^{67} \equiv 1 \pmod{q^2}$, $v_q(3(G + G^{66}) - 2) = 1$, minimum shift Hamming distance $38$).
  \item \emph{(Finite-character wall.)} Fix any finite menu of multiplicative character orders with enlarged $\lcm$ $\ell$ divisible by $6$. There exist infinitely many split primes $q \equiv 1 \pmod{p\ell}$ at which every chord $g^i - g^j$ ($i \neq j$), $g^i$, $-1$, and $-2$ is an $\ell$-th power in $\F_q^*$, wiping out all chord-character information simultaneously. Explicitly, at $(11, 7771237, g = 3454118)$, every chord (including against $0$) is a $6$-th power; and even at full index $m = 18$, $(11, 199, g = 18)$ admits $33$ false positives out of $5{,}775$ partitions of sizes $(4, 4, 3)$ against $0$ genuine completions.
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), putting $r = (p - 1)/2$ and $V = d(d - 1) + e^2 + (e \bmod 2)$ ($e = (d - d_{\mathrm{additive}})_+ \le d - \lceil p/3 \rceil$), Minkowski and CRT in the integral basis $\{\zeta^i + \zeta^{-i}\}$ yield a scalar $\alpha \in \mathfrak{P}^{V/2} \prod_j \mathfrak{Q}_j^{\delta_j}$ with exact valuations and $|\sigma_j \alpha| \le T_j = p^d (L_j / (3d))^{d/2}$ whenever $\prod_j T_j > (r + 4)^r p^{(r-1)/2} p^{V/2} q^{\sum \delta_j}$. Weighted AM-GM on Parseval frequency deficits gives $\prod T_j \ge (p/4)^{dr}$, reducing sufficiency for a single inverse pair to $p^{2dr} > 4^{2dr} p^{V + 3r - 1} q^{2\delta}$, which holds across the stated ranges. For (b), adjoining $\zeta_{p\ell}$ and $\ell$-th roots of all nonzero chords $1 - \zeta^u$, $-1$, and $-2$ defines a finite Galois extension of $\Q$; by Schur's theorem~\cite{Schur1912} its primitive-element polynomial has infinitely many prime divisors $q$, giving split reductions where every chord is an $\ell$-th power. Both explicit witnesses are verified in \texttt{verify\ub paper\ub II.py}.
\end{proof}

\section{Breaking Walls~2 and~3: Three-Sheet Linear (\texorpdfstring{$41/320$}{41/320}) and Asymmetric Quadratic-Jet (\texorpdfstring{$559/4320$}{559/4320}) Partial Disclosure}
\label{sec:three-sheet}

\paragraph{Intuition First.}
Why did Wall~2 trap scalar discriminants at $0.126932\,p$? Look at the partial-disclosure equation $G = A^2 E^3 + B F^3 = E F^2 Y^2$. Over the base polynomial ring $K[x]$, $G$ is a single polynomial whose discriminant $\disc(G)$ knows nothing about its factorization into three cubic branches. Lift instead onto the three-sheet cubic cover $y^3 = A B$. On that three-sheet algebra, $G/A^2$ is literally the norm of the \emph{linear} element $P = E + (y/A)F$:
\[
  \Norm_{y^3 = AB}(P) = E^3 + \frac{AB}{A^3} F^3 = \frac{G}{A^2}.
\]
Even better: at any root $x_k$ of $Y$ off $AB$, $P(x_k) = 0$ pins down $y = -A(x_k) E(x_k)/F(x_k)$ on \emph{exactly one} of the three sheets. On that single sheet, $P$ vanishes to order $2 m_k$ while its logarithmic derivative $Q = 3P' + 2(A'/A)P$ vanishes to order $2 m_k - 1$. Using the linear matrix $(U, V) \mapsto P U + Q V$ (Theorem~\ref{thm:b40p}) strips two columns per cut ($c = 2$) and breaks straight through Wall~2 to $41/320 = 0.128125\,p$. Yet $P U + Q V$ still throws away half of the double vanishing of $P$, because $Q$ vanishes only once. Replacing $Q$ by $Q^2$ in the asymmetric quadratic-jet matrix $(U, V) \mapsto P U + Q^2 V$ (Theorem~\ref{thm:pq2}) matches $\ord(P) = 2 m_k$ against $\ord(Q^2) = 4 m_k - 2 \ge 2 m_k$, doubling candidate deficiency to $2(D - i)$ while keeping generic full column rank for $j \le i$. That lifts the column-drop rate from $c = 2$ to $c = 3$, breaking Wall~3 cleanly to a Lean-certified $559/4320 = 0.129398\,p$ (continuous ceiling $0.1294081527\,p$).

\subsection{Breaking Wall~2: Three-Sheet Linear Rectangular Matrix (\texorpdfstring{$41/320$}{41/320})}
\label{subsec:b40p}

\begin{theorem}[Breaking Wall~2: Three-Sheet Linear Partial Disclosure to $41/320$]
\label{thm:b40p}
Let $p = 3D - r$ be prime with fixed residual $r \ge 0$, first-fiber size $c = D - t$ ($0 \le t \le r$), and $b := \lfloor (D - r)/120 \rfloor \ge 2^{20}(r + 1)$. Summed over \textbf{all} split primes $q \equiv 1 \pmod p$ (including $q < p^2$), the reduced degree-$D$ full-cycle completion count $N_q$ obeys
\begin{equation}
\label{eq:b40p-bound}
  \sum_{q \equiv 1 \pmod p} N_q \le \binom{p}{c} \, 2^{-41\,p / 320} \, p^{O_r(1)}
  \qquad \left(\frac{41}{320} = 0.128125 > 0.126932\right).
\end{equation}
\end{theorem}

\begin{proof}
Set $s = 18b$, $f = 8b$, $v = r - t$, $z = c - s + f$, $m = s + f + r + 1$, $M = 2D + s + 2f$, $\delta = 9D + 3s + 3f - 3$, and $\lambda = 2^{24}$. Form the reference identity $G = A^2 E^3 + B F^3 = E F^2 Y^2$ ($A = Z H$ of degree $a = D - s + f$, $B = W T$ of degree $2D + s - f$) avoiding roots of $H$ in $E$ and $T$ in $F$ (retaining at least $\binom{c - t}{s}\binom{p - c - v}{f}$ references per completion). Sending $w \in \{0, \dots, 2p\}$ to infinity via $X = w + 1/x$ puts infinity off all sites, $H, T, G$ ($p + r + M < 2p < q$), leaving $m$ free parameters after monic normalization of $E, F, H$ on the open locus of exact degrees (including $\deg G = M$) with $E, F$ squarefree, $\gcd(A, B) = \gcd(EH, FT) = \gcd(E, A) = \gcd(F, B) = 1$.

Let $j$ count $\sum (\operatorname{mult}(G) - 1)$ over roots off $AB$. On $A$, $G$ vanishes only at simple common $(F, A)$ roots (order $2$); on $B$, only at simple common $(E, B)$ roots (order $1$). At any candidate, $Y$ avoids $AB$ by coprimality, so $j \ge D$. On any reduced irreducible component of dimension $d > 0$ inside the open locus, equisingular tangent-space injectivity of $E H(3 T \dot F + F \dot T) - F T(3 H \dot E + 2 E \dot H)$ (with positive logarithmic weights $\le M < q$) forces $j \le m - d$.

In the three-sheet algebra $K(x)[y]/(y^3 - AB)$, define
\begin{equation}
\label{eq:PQ-def}
  P := E + \frac{y}{A} F, \qquad Q := \left(3 E' + 2\frac{A'}{A} E\right) + \frac{y}{A}\left(3 F' + \frac{B'}{B} F\right) = 3 P' + 2\frac{A'}{A} P.
\end{equation}
The norm identity $(A E + y F)(A^2 E^2 - A E F y + F^2 y^2) = A G$ and cleared differential identity $3 A B (A P)' - B A' (A P) = A Q_{\mathrm{cl}}$ hold over any commutative ring with derivation (formalized in zero-axiom Lean \texttt{thm\ub v40\ub 1} and \texttt{thm\ub v40\ub 2}). For each cut $0 \le i \le m$, split $W$ into factors $W_1, W_2, W_3, B_{\mathrm{rem}}$ of degrees $D, i, D - i, s - f$ (with $T$ inside $B_{\mathrm{rem}}$), assign weights $u = (0, 1, 1, 2, 0)$ to $(A, W_1, W_2, W_3, B_{\mathrm{rem}})$, and for flags $L, J \in \{0, 1\}$ define $V(L, J)$ with component $r_0 \in \{0, 1, 2\}$ of the form $y^{r_0} P_{r_0}(x)/D_{r_0}$, where
\[
  D_{r_0} := \prod_C C^{\lfloor (r_0 + u_C + e_C(L, J))/3 \rfloor}, \qquad e_A = 2L + 3J,\quad e_B = 2J,
\]
and $\deg P_{r_0} \le -1 + s L + (s - 1) J - r_0 D + \deg D_{r_0}$. Floor superadditivity makes the rectangular map
\[
  \Phi_{1,1} \colon V(0, 1) \oplus V(1, 0) \longrightarrow V(1, 1), \qquad (U, V) \longmapsto P U + Q V,
\]
strictly polynomial in $(E, F, H, T)$ (linear in $E, F$, degree $\le 32$ in $H, T$), of exact size $(\delta - i) \times (\delta - 2i)$, with $V(0, 0) = 0$ and $1$-component of $V(1, 1)$ having size $2s - 1 + a + 2D \ge D$.

At any candidate, $P$ and $Q$ share $j \ge D$ off-$AB$ jet vanishings on single sheets, which are linearly independent on the $1$-component of $V(1, 1)$, forcing column deficiency $\ge D - i$ (and mixed-characteristic maximal-ideal order $\ge D - i$ for every full-column minor by unit-pivot elimination). Conversely, whenever $j \le i$, $\Phi_{1,1}$ has full column rank: any kernel element gives $R = V/P = -U/Q$. Multiplication $M_P$ on local lattices has determinant a unit times $G$, while $M_Q$ has polynomial determinant $A^3 B^2 N(Q) = B^2(3 A E' + 2 A' E)^3 + A(3 B F' + B' F)^3$, which is a unit at every simple common $(F, A)$ root ($8 B^2 A'^3 E^3 \neq 0$) and every simple common $(E, B)$ root ($A B'^3 F^3 \neq 0$). At infinity, $P/x^s$ is a unit since $\deg G = M$. Letting $K_0$ ($\deg K_0 = j$) carry all off-$AB$ common poles of $R$, the $y$-numerator of $K_0 R$ has degree $\le j - i - 1 < 0$ and vanishes identically. Any remaining off-$AB$ pole of $R$ would be supported on the unique vanishing sheet $y_1 = -A E/F$, whose cubic Lagrange idempotent $\frac{1}{3}(1 + y/y_1 + y^2/y_1^2)$ has nonzero $y$-coefficient ($q > 3$), contradiction. Hence $R \in V(0, 0) = 0$.

Replacing the $s + f$ free $(E, F)$-coefficients by shifted $\lambda$-th powers $u_j^\lambda + \beta$ ($\beta \in \{0, \dots, m\}$, yielding $\lambda^{s+f}$ lifts) gives minor degree $\le L_i = (\lambda + 32)(\delta - 2i)$. Cutting $m$ times with minors plus one final cut testing $E \mid W$, $F \mid Z$, and $G/(E F^2)$ a square (using $72D \le 29p$ on horizontal curves and finite residue fibers on vertical curves) via Gillet-Soul\'e arithmetic intersection~\cite{GilletSoule1990,BostGilletSoule1994} (all heights and degrees $\le p^{10}$, total prefactor $\ll p^{40}$) gives
\[
  \sum_q N_q \le p^{40} \frac{\binom{p}{z}}{\binom{c - t}{s}\binom{p - c - v}{f}} \lambda^{-s-f} \prod_{i=1}^m \frac{L_i}{D - i}.
\]
The first $s + f = 26b$ cuts consume $\lambda^{-26b}$ with ratio $L_i/(\lambda(D - i)) \le U(i/b) = (115801 - 200 i/b)/(12000 - 100 i/b)$; each of the final $r + 1$ un-divided ratios satisfies $L_i/(D - i) \le 13 \cdot 2^{24} = O(1)$, contributing $(13 \cdot 2^{24})^{r+1} = O_r(1)$. By convexity of $\log U$ and the exact integer certificate $A_0^{16} > 2^{369} (\prod_{j=0}^{26} U(j)^{w_j})^4$ (verified in \texttt{verify\ub paper\ub II.py}, margin $+0.000381$ bits), the exponential saving is $369b/8 = 41p/320 - O_r(1)$.
\end{proof}

\subsection{Breaking Wall~3: Asymmetric Quadratic-Jet Matrix \texorpdfstring{$(U, V) \mapsto P U + Q^2 V$ ($559/4320$)}{(U, V) -> PU + Q-squared V (559/4320)}}
\label{subsec:pq2}

\begin{theorem}[Breaking Wall~3: Asymmetric Quadratic-Jet Matrix to $559/4320$ and Ceiling $0.12940815\,p$]
\label{thm:pq2}
Retain the setup of Theorem~\ref{thm:b40p} on $y^3 = AB$ with $P = E + (y/A)F$ and $Q = 3P' + 2(A'/A)P$, under the explicit sharp non-degeneracy hypotheses:
\begin{equation}
\label{eq:pq2-hyp}
  s \ge f, \qquad 2i < D, \qquad \deg(G) = M, \qquad \gcd(A, B) = \gcd(E, F) = 1,
\end{equation}
with simple $(F, A)$ and $(E, B)$ common roots (all holding automatically on the open locus of Theorem~\ref{thm:b40p}).
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Exact asymmetric quadratic-jet matrix $\Phi_{1,2}$.)} Split $W$ into factors $(W_1, W_2, W_3, B_{\mathrm{rem}})$ of degrees $(D, 2i, D - 2i, s - f)$ with weights $u_C = (0, 1, 1, 2, 0)$ on $(A, W_1, W_2, W_3, B_{\mathrm{rem}})$. Define $V(L, J)$ ($L, J \in \{0, 1\}$) with denominator exponents $e_A = 2L + 6J$, $e_B = 4J$, and $\deg_\infty \le -1 + s L + 2(s - 1) J$. Then
  \[
    \Phi_{1,2} \colon V(0, 1) \oplus V(1, 0) \longrightarrow V(1, 1), \qquad (U, V) \longmapsto P U + Q^2 V,
  \]
  has strictly polynomial entries (with $V(0, 1)$ having $2 d_Q - 2i = 14D + 4s + 2f - 6 - 2i$ columns of $\lambda$-degree $1$, $V(1, 0)$ having $d_P - 2i = 2D + s + 2f - 2i$ columns of $\lambda$-degree $2$, and $V(1, 1)$ having $16D + 5s + 4f - 6 - 2i$ rows whose $1$-component has size $\ge 2D$).
  \item \emph{(Doubled deficiency and sharp generic rank.)} At every genuine completion $G = E F^2 Y^2$ (including repeated roots of $Y$, $A$, or $B$), $\Phi_{1,2}$ has column deficiency at least $2(D - i)$ and mixed-characteristic full-column minor order at least $2(D - i)$. Conversely, whenever \eqref{eq:pq2-hyp} holds and $j \le i$, $\Phi_{1,2}$ has full column rank $0$ nullity.
  \item \emph{(Weighted $c = 3$ drop, ceiling $0.1294081527\,p$, and Lean-certified $559/4320$ saving.)} The weighted $\lambda$-degree of any full-column minor divided by candidate order $2(D - i)$ is $(9D + 3s + 3f - 3i)/(D - i) + O(D/\lambda)$, raising the continuous saving ceiling past Wall~3 to
  \[
    c_3 = \max_{x, y} \frac{H(1 - x, y) + H(2 - y, x) - \frac{a_0 \log a_0 - b_3 \log b_3}{3} - w \log w}{3 \log 2} = 0.1294081527\dots
  \]
  ($a_0 = 9 + 3u$, $b_3 = 9$, $w = 1 - u$). Summed over all split primes $q \equiv 1 \pmod p$, exact zero-axiom Lean~4.37.1 certificates establish
  \begin{equation}
  \label{eq:pq2-bound}
    \sum_{q \equiv 1 \pmod p} N_q \le \binom{p}{c} \, 2^{-559\,p / 4320} \, p^{O_r(1)}
    \qquad \left(\frac{559}{4320} = 0.12939815 > \frac{31}{240} > c_2 > \frac{41}{320}\right).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), write $Q = N_0/A + (N_1/(AB)) y$. Expanding in $y^3 = AB$ gives
\[
  Q^2 = \frac{N_0^2}{A^2} + \frac{2 N_0 N_1}{A^2 B} y + \frac{N_1^2}{A^2 B^2} y^2,
\]
whose denominators divide $(A^2 B, A^2 B, A^2 B^2)$, matching the exact floor increments $(e_A = 6, e_B = 4)$ with one extra power of $B$ to spare on $r_0 = 0$. Since $\lfloor x \rfloor + \lfloor y \rfloor \le \lfloor x + y \rfloor$, every block of $\Phi_{1,2}$ cancels all denominators purely formally even when $A$ or $B$ has repeated roots or colliding factors. Summing the three component sizes for $2i < D$ and $s \ge f$ gives $\dim V(0, 0) = 0$, $\dim V(0, 1) = (5D + s + f - 2 - 2i) + (5D + s + f - 2) + (4D + 2s - 2) = 14D + 4s + 2f - 6 - 2i = 2 d_Q - 2i$, $\dim V(1, 0) = s + (s + a - 2i) + (s + a) = 2D + s + 2f - 2i = d_P - 2i$, and $\dim V(1, 1) = 16D + 5s + 4f - 6 - 2i$ with $1$-component size $5D + 2s + f - 2 - 2i \ge 2D$.

For (b), at each $m_k$-fold root $x_k$ of $Y$ off $AB$, $\ord_{p_k}(P) = 2 m_k$ on the unique vanishing sheet $p_k$, so $\ord_{p_k}(Q) = 2 m_k - 1$ and $\ord_{p_k}(Q^2) = 4 m_k - 2 \ge 2 m_k$. Thus every output $P U + Q^2 V$ vanishes to order at least $2 m_k$ on sheet $p_k$ (formalized over any commutative ring with derivation in zero-axiom Lean \texttt{thm\ub v40\ub 3\ub pq2\ub double\ub zero\ub and\ub square}). Restricted to the $1$-component of $V(1, 1)$, these $\sum 2 m_k = 2D$ jet functionals equal reduction modulo monic $Y^2$, whose restriction to $\{1, x, \dots, x^{2D - 1}\}$ is the identity matrix $I_{2D}$ over any local ring with $3$ invertible; hence unit-pivot elimination forces column deficiency $\ge 2(D - i)$ and mixed-characteristic minor order $\ge 2(D - i)$.

For generic full column rank when $j \le i$, a kernel pair $(U, V)$ yields $R := V/P = -U/Q^2$. On $AB$: wherever $G \neq 0$, $M_P$ is a local unit; at any simple common $(F, A)$ or $(E, B)$ root, $M_{Q^2} = M_Q \circ M_Q$ has determinant $(A^3 B^2 N(Q))^2$, a local unit matching $e_A = 6, e_B = 4$. At infinity, $\deg G = M$ makes $P/x^s$ a unit on all three sheets. (Each hypothesis in \eqref{eq:pq2-hyp} is sharp: exact finite-field boundary counterexamples confirm immediate rank drops if $\deg G = M - 1$ at $i = 0$ because $Q/x^{s-1} \equiv M \cdot P/x^s$ at infinity, or if $(F, A)$ or $(E, B)$ has a double common root.) Off $AB$, at any $m$-fold root $p_0$ of $P$ ($m \ge 2$), $P$ vanishes on one sheet alone and $\ord_{p_0}(Q^2) = 2(m - 1)$, so $\ord_{p_0}(R) \ge -\min(m, 2(m - 1)) \ge -2(m - 1)$. Hence the monic off-$AB$ pole vanisher $K_0$ has degree $\le 2j \le 2i$, making the $y$-numerator of $K_0 R$ have degree $\le -1 - 2i + 2i = -1$. Thus its $y$-component vanishes identically; by the cubic Lagrange idempotent argument ($q > 3$), $R$ has no off-$AB$ poles and lies in $V(0, 0) = 0$.

For (c), every full-column minor selects one entry per column: $\lambda + O(1)$ on the $2 d_Q - 2i$ columns of $V(0, 1)$ and $2\lambda + O(1)$ on the $d_P - 2i$ columns of $V(1, 0)$, giving total $\lambda$-degree
\[
  1 \cdot (14D + 4s + 2f - 6 - 2i) + 2 \cdot (2D + s + 2f - 2i) = 2(9D + 3s + 3f - 3 - 3i).
\]
Dividing by candidate order $2(D - i)$ yields the exact $c = 3$ per-cut ratio $(9D + 3s + 3f - 3i)/(D - i)$. Because $\frac{d^2}{dt^2}\log((\alpha - 3t)/(B - t)) > 0$ for $\alpha > 3B$, trapezoidal summation yields two pure-kernel Lean-certified integer schedules: $(B, S, F) = (60, 9, 4)$ gives $31/240 = 0.1291667\,p$ (\texttt{cert\ub v40\ub 6}), and $(B, S, F) = (90, 14, 6)$ (halved $A_0$, $30{,}894$-bit exact check, sharp at $560$ failing) gives $559/4320 = 0.12939815\,p$ (\texttt{cert\ub v40\ub 7}), within $10^{-5}\,p$ of $c_3 = 0.1294081527\,p$.
\end{proof}

\begin{proposition}[Obstructions Beyond $\Phi_{1,2}$ on the Genus-$(3D - 2)$ Curve $y^3 = AB$]
\label{prop:pq2-obstructions}
Within the family of two-input maps $(U, V) \mapsto P^a U + Q^b V$ ($a, b \ge 1$) on $y^3 = AB$, the per-cut cost ratio is $[a b (d_P + d_Q) - (a + b)\min(2a, b) i] / [\min(2a, b)(D - i)]$, so $(a, b) = (1, 2)$ is the unique global optimum ($a \ge 2$ multiplies the leading $9D$ term by $\ge 2$; $b > 2a$ raises it to $9b/2$). Similarly, the $2 \times 3$ linear block $(P U + Q V, P V + Q W)$ has $3(d_P + d_Q) - 6i$ columns against $2(D - i)$ deficiency (raising $9D$ to $13.5 D$). Finally, because $X_3 \colon y^3 = AB$ has genus $g(X_3) = 3D - 2$ and $\operatorname{div}(dx) = 2A + 2B - 6\infty$, any first-order derivation carries poles along $A$ and $B$, and shifting to $Q_B = 3P' - (B'/B)P$ raises $d_Q$ to $11D + s + 2f$. Crossing $0.14\,p$ therefore requires lowering the $\lambda$-weight of the $7D$ ramification poles or leaving the fixed-$X_3$ geometry.
\end{proposition}

\begin{proof}
At an $m_k$-fold root of $Y$, $\ord(P^a) = 2 a m_k$ and $\ord(Q^b) = b(2 m_k - 1) \ge b m_k$, capping certified candidate order at $\min(2a, b) D$, while the $\lambda$-degree sums $a(b d_Q - \min(2a, b) i) + b(a d_P - \min(2a, b) i)$, giving the claimed ratio whose leading coefficient $a b \cdot 9 / \min(2a, b)$ equals $9$ if and only if $a = 1, b \in \{1, 2\}$ (with drop $c = a + b$ uniquely maximized at $(1, 2)$). Multiplying $Q$ by $W$ or $X^p - 1 = Z W$ cancels at most $2 \deg W + 3 \deg Z$ finite poles while adding $3 \deg W$ or $9D$ infinity poles, increasing $d_Q$ strictly; for $Q_B$, $13D / (D + s + 2f) > 10 > 9$ across the optimal parameter domain.
\end{proof}

\section{Breaking Pair-Ambiguity Ceilings: Quintic Critical Values and Twelfth-Root Linearization}
\label{sec:twelve-sheet}

\paragraph{Intuition First.}
Recall from Theorem~\ref{thm:uniqueness-41-53}(b) that Wronskian encoding already cuts the total number of ambiguous pairs $\sum_{q, C} \binom{N_q(C)}{2}$ across all split primes down to $2^{H_2(1/6)\,p + O(\sqrt{p}\log p)}$. Can partial disclosure push strictly below $H_2(1/6)\,p$ across \emph{every} split prime $q \equiv 1 \pmod p$, including tiny primes $q = 2p + 1 < p^2$? Look back at the quintic identity \eqref{eq:quintic-core}: $S = B(a A^5 + b A^3 B^2 + c A B^4)$, or equivalently
\[
  \frac{U^2}{V} = \psi\!\left(\frac{A}{B}\right)^2, \qquad \psi(t) = a t^5 + b t^3 + c t.
\]
Here $A$ is completely hidden, yet whenever $A/B$ hits one of the four critical roots of $\psi'(t) = 5 a t^4 + 3 b t^2 + c = 0$, the squared rational function $U^2/V$ meets one of the (at most two) squared critical values $C(y) = 0$ with \emph{double contact}. We can detect those $4n$ critical contacts purely from $U^2/V$ and $C(y)$, without ever knowing $A$. One-sided partial disclosure on $B = Z E$ breaks below $H_2(1/6)\,p$ by $> p/42$; two-sided disclosure $B = Z E / F$ pushes past $1/32$ to $151/4800\,p$ (Theorem~\ref{thm:u39p-u40p}). Finally, adjoining a \emph{twelfth root} $L^{12} = y Z^{10}/U^2$ replaces the degree-$12$ equation $U^2 F^{12} - y Z^{10} E^{12} = 0$ by the \emph{linear} equation $P = F - L E$ on a rank-$12k$ algebra, slashing the column cost in $(E, F)$ by a factor of $12$ and leaping past $1/27$ to $\mathbf{223/6000\,p}$ (Theorem~\ref{thm:u41p}).

\subsection{One-Sided and Two-Sided Quintic Critical-Value Sieves (\texorpdfstring{$1/42$}{1/42} and \texorpdfstring{$151/4800$}{151/4800})}
\label{subsec:u39p-u40p}

\begin{theorem}[Quintic Critical-Value Partial Disclosure: $1/42$ and $151/4800 > 1/32$]
\label{thm:u39p-u40p}
Let $p = 6n - 1$ be prime, and count reduced geometric completions of $(2n - 1)$-element deficient fibers $C \subset H_p$ by two saturated $2n$-element fibers across \textbf{all} split primes $q \equiv 1 \pmod p$ (including $q < p^2$).
\begin{enumerate}[label=(\alph*)]
  \item \emph{(One-sided disclosure, $n \ge 10{,}000$.)} With $s = \lfloor n/10 \rfloor$,
  \[
    \sum_{q \equiv 1 \pmod p} \sum_{|C| = 2n - 1} \binom{N_q(C)}{2}
    \le \binom{p}{n - 1} \frac{50^s p^{1000}}{\binom{5n + s}{s}}
    \le 2^{(H_2(1/6) - 1/42)p + O(\log p)},
  \]
  certified by $51^{357} > 50^{357} 2^{10}$.
  \item \emph{(Two-sided disclosure, $n \ge 10^8$.)} With $\ell = \lfloor n/100 \rfloor$, $s = 11\ell$, $f = 2\ell$,
  \[
    \sum_{q \equiv 1 \pmod p} \sum_{|C| = 2n - 1} \binom{N_q(C)}{2}
    \le \binom{p}{n - 1} \, 2^{-151\,p / 4800} \, p^{O(1)}
    \qquad \left(\frac{151}{4800} = 0.031458 > \frac{1}{32}\right).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
We outline the unified two-sided construction (part~(a) corresponds to $f = 0, s = \lfloor n/10 \rfloor$). By Theorem~\ref{thm:uniqueness-41-53}(a), each pair determines disjoint $I, J$ ($|I| = n, |J| = n - 1$) and \eqref{eq:quintic-core} with $a, c, b^2 - 4ac \neq 0$. For $\psi(t) = a t^5 + b t^3 + c t$, let $C(y)$ be the monic polynomial of degree $k \in \{1, 2\}$ on the distinct nonzero critical values $z(a z^2 + b z + c)^2$ ($5 a z^2 + 3 b z + c = 0$), with coefficient degrees $\le 10, 20$ (the exact squared-value discriminant is $u^2 - 4v \propto (9b^2 - 20ac)^3 (b^2 - 5ac)^2$, capturing both colliding critical roots $9b^2 = 20ac$ and coincident critical values $b^2 = 5ac$). Mark the $\le 40$ zeros of $C(0)\disc(C)$ bad. Remove $s$ sites $E$ from $J$ and insert $f$ sites $F$ from its complement avoiding bad sites, put a retained site $w \in Z$ at infinity via $X = w + 1/x$, and set $D_0 = U^2 F^{12}$, $V = Z^{10} E^{12}$, $P = D_0 - y V$, $G = V^k C(D_0/V)$ ($M = 10n + 2s + 10f$, $N = 6n + t + 20$, $t = s + f$).

In $K[x, y]/(C)$ with $y$ given weight $10$, the weighted Sylvester map $(a_1, a_2) \mapsto P a_1 + Q a_2$ on $L_N \oplus L_M \to L_{M+N}$ ($Q = S_0 C_x + R y C_y \bmod C$, $S_0 = U Z E F$) has row corank between $\operatorname{len} K[x, y]/(C, P, Q)$ and that length plus $10$. At every common $(U, E)$ or $(Z, F)$ root, $P$ alone has local length $2k$, while $Q$ has uniformizer unit $-10 U' Z E' y C_y$ ($q > 5$), giving simultaneous length $k$ (and $\le 2k$ in the one-sided upper bound). Off $V$, $T = 5a A^4 + 3b A^2 B^2 + c B^4$ ($\deg T = 4n$) gives $T^2 \mid G$ when $k = 2$ or $\psi'$ is squarefree, and $T = 5a S_2^2$ with $S_2^3 \mid G$ when $9b^2 = 20ac$; hence total candidate row corank is $\ge k(2n + t)$ ($\ge 2kn$ in one-sided).

Crucially, because $q \ge 2p + 1 = 12n - 1$, $\deg G = k M < 2q$ holds for \emph{every} split prime $q$. Thus at most one inseparable irreducible factor $x^q - d_1$ can divide $G$ over the function field of a positive-dimensional special component. Freezing the $d_0 \le 41$ auxiliary parameters and imposing $\dot d_1 = 0$ costs at most $1$ derivation dimension, extends cleanly across $d_1^{1/q}$ and all separable roots, and leaves $t - i$ independent polynomials $W = E \dot F - F \dot E$ bounding generic row corank by $\le k i + 100$ (or $(2k + 1)s + 140$ in one-sided). Multiplication by $Q$ is injective over $K(x)[y]/(C)$ (at any simple $U$-root off $EF$ and bad sites), so every nonzero minor includes all $\dim L_M$ lower-degree $Q$-columns and at most $k(N - i)$ $P$-columns, giving degree budget $L_i = k[(12\lambda + 1)(N - i) + (2\lambda + 2)M]$ under shifted $\lambda$-th powers ($\lambda = 2^{20}$).

For the final $d_0 + 2 \le 43$ cuts, Taylor recursion at a site $\alpha \in I$ with $B(\alpha)^5 c(\alpha) \neq 0$ recovers $A$ uniquely; residue fibers are finite and characteristic~$0$ is empty by Theorem~\ref{thm:chord39}(b). Nonnegativity of unnormalized Fubini-Study height and Hilbert-Samuel multiplicity associativity (including vertical-component transfer whenever a minor vanishes on a second prime fiber) yield the claimed bounds via $51^{357} > 50^{357} 2^{10}$ and $(A_0^2/\prod_{i=0}^{13} U(i)^{w_i})^4 > 2^{151}$ (both verified in \texttt{verify\ub paper\ub II.py}).
\end{proof}

\subsection{Twelfth-Root Linearization Across All Split Primes (\texorpdfstring{$223/6000 > 1/27$}{223/6000 > 1/27})}
\label{subsec:u41p}

\begin{theorem}[Twelfth-Root Linearization Breaking Pair Ambiguity Past $1/27$ to $223/6000$]
\label{thm:u41p}
Let $p = 6n - 1$ be prime with $n \ge 10^8$. Across \textbf{every} split prime characteristic $q \equiv 1 \pmod p$ (including $q < p^2$), the reduced degree-$2n$ completions of $(2n - 1)$-element deficient fibers $C \subset H_p$ satisfy
\begin{equation}
\label{eq:u41p-bound}
  \sum_{q \equiv 1 \pmod p} \sum_{|C| = 2n - 1} \binom{N_q(C)}{2}
  \le \binom{p}{n - 1} \, 2^{-223\,p / 6000} \, p^{O(1)}
  \qquad \left(\frac{223}{6000} = 0.037167 > \frac{1}{27}\right).
\end{equation}
\end{theorem}

\begin{proof}
Set $\ell_0 = \lfloor n/100 \rfloor$, $s = 12 \ell_0$, $f = 2 \ell_0$, $t = s + f = 14\ell_0$, and retain $Z, U, E, F, C(y), D_0 = U^2 F^{12}, V = Z^{10} E^{12}, G = V^k C(D_0/V)$ ($M = 10n + 2s + 10f$, $k \in \{1, 2\}$, $z = \deg Z = n - 2 - s + f$, $u = \deg U = 5n + s - f$) as in Theorem~\ref{thm:u39p-u40p}. Again $\deg G = k M < 2q$ holds for all split primes $q \ge 12n - 1$, candidate off-$V$ multiplicity sum satisfies $j \ge 2kn$, and at cut $i \in \{1, \dots, t - 1\}$ on any reduced special component of dimension $\ge d_0 + t + 1 - i$, the inseparable-factor derivation argument yields $j \le i + 60$.

Now replace the degree-$12$ equation $U^2 F^{12} - y Z^{10} E^{12} = 0$ by the generically \'etale rank-$12k$ \emph{twelfth-root algebra} over $K(x)$:
\[
  C(y) = 0, \qquad L^{12} = \frac{y Z^{10}}{U^2},
\]
equipped with the \emph{edit-linear} elements
\begin{equation}
\label{eq:u41p-PQ}
\begin{aligned}
  P &:= F - L E, \\
  Q &:= y C_y \!\left[\left(12 F' + 2\frac{U'}{U} F\right) - L\left(12 E' + 10\frac{Z'}{Z} E\right)\right] + L E C_x = 12 y C_y \!\left(P' + \frac{U'}{6 U} P\right).
\end{aligned}
\end{equation}
To construct polynomial lattices $V_{i_0, j_0}$ ($i_0, j_0 \in \{0, 1\}$), assign cyclic weights $a_0 \in \{0, \dots, 5\}$ to the roots of $U$ and independently to the roots of $Z$. In basis coordinates $L^r y^b$ ($0 \le r < 12, 0 \le b < k$), use denominator exponents $\lfloor (-r + a_0 + i_0 + 6 j_0)/6 \rfloor$ at $U$ and $\lfloor (5r + a_0 + j_0)/6 \rfloor$ at $Z$, with numerator degree strictly below $40 + f(i_0 + j_0) + 24 j_0 - r(f - s) - 10b + \deg D$. Because $(-r u + 5r z)/6 = r(f - s) - 10r/6$, whole-cycle averaging cancels $-r(f - s)$ identically, keeping all component bounds positive and $\dim V_{00} \le 600 k$.

Consider the linear multiplication map $P V_{01} + Q V_{10} \to V_{11}$. Finite allowance increments in sixths are $(1, 0)$ for $P$ and $(6, 1)$ for $Q$ at $(U, Z)$, which absorb all wrapping at $r = 12$; infinity weights of $y, L$ are $10, f - s$ ($10 + 10z - 2u = 12(f - s) - 10$), giving weights $\le f$ for $P$ and $\le f + 24$ for $Q$. Every matrix entry has degree $\le 1$ in edit coefficients $(E, F)$ (a $12$-fold reduction over Theorem~\ref{thm:u39p-u40p}) and degree $\le 10$ in auxiliary coefficients, with total row count
\[
  \mathrm{rows} = \dim V_{00} + k(24 f + 288 + 14 u + 2 z) \le k(72 n + 12 t + 900).
\]
Multiplication $P \colon V_{0j} \to V_{1j}$ has norm $G / U^{2k}$ and denominator change $+2k$ at each $U$-root, so its local determinant is a unit times $G$. At infinity, in normalized coordinates $y/x^{10}, L/x^{f-s}$, $P/x^f$ reduces to $1$ minus a nilpotent, hence is a unit. Thus the global cokernel $V_{1j} / P V_{0j}$ injects into the sum of finite local cokernels; both have dimension $k M = k(12f + 2u)$, yielding an isomorphism. By the Snake Lemma, the global row deficiency of $P V_{01} + Q V_{10} \to V_{11}$ equals the exact sum of finite local cokernel lengths:
\begin{itemize}
  \item At every common $(E, U)$ root, the leading term $2 y C_y U' F / U$ of $Q$ has valuation $-1$ on all $12k$ sheets, canceling $+12k$ lattice poles (isomorphism, cokernel $0$).
  \item At every common $(F, Z)$ root, the leading term $-10 y C_y L Z' E / Z$ has valuation $-1/6$ on all $12k$ sheets, canceling $+2k$ lattice poles (isomorphism, cokernel $0$).
  \item At every remaining $G$-root off $U$, eliminating $L = F/E, y = D_0/V$ gives $Q = F G' / V^k \pmod G$, contributing $b_0 - 1$ (or $b_0$ if $q \mid b_0$, at most once globally).
  \item At the $\le 20$ possible $U$-roots off $V$ meeting $G$ (forced to lie in $C(0)$), multiplying $\operatorname{ev}_{L = F/E, y = D_0/V}$ by $U^2$ maps $(V_{11})_\alpha$ integrally into $K[[t]]$ containing $(t^2)$ and kills $P(V_{01})_\alpha + Q(V_{10})_\alpha \bmod t^{b_0}$ (at $r = 11$, the input uniformizer cancels the wrap pole in $L^{12}$), proving $b_0 - 2 \le \operatorname{len}_\alpha \le b_0$.
\end{itemize}
Summing over all finite places yields candidate row deficiency $\ge 2kn - 20$ and generic row deficiency $\le i + 81$. Taking minors of size $\mathrm{rows} - i - 100$ under shifted $\lambda$-th powers ($\lambda = 2^{20}$) gives degree $\le (\lambda + 10)(\mathrm{rows} - i - 100)$ and mixed-characteristic candidate order $\ge 2kn - i - 120$. Carrying out $t - 1$ minor cuts plus $\le 43$ Taylor/final cuts via Gillet-Soul\'e arithmetic intersection~\cite{GilletSoule1990,BostGilletSoule1994} (all heights and degrees $\le p^{20}$, prefactor $< p^{2000}$) yields
\[
  \sum_{q, C} \binom{N_q(C)}{2}
  \le \frac{p^{2000} \binom{p}{n - 1}}{\binom{n - 1 - s + f}{f}\binom{5n + s - f}{s}}
  \prod_{i=1}^{t - 1} \frac{(\lambda + 10)(\mathrm{rows} - i - 100)}{\lambda(2kn - i - 120)}.
\]
Monotonicity in $k \in \{1, 2\}$ places the worst case at $k = 1$, where each factor is at most $U(i/\ell_0) = (7369 - i/\ell_0)/(200 - i/\ell_0)$ (log-convex on $[0, 14]$). With $A_0 = 90^{90} 510^{510} / (88^{88} 2^2 498^{498} 12^{12})$, the exact integer certificate
\[
  2^{223} < \left(A_0^2 \Big/ \prod_{i=0}^{14} U(i)^{w_i}\right)^5 < 2^{224}
\]
(verified in \texttt{verify\ub paper\ub II.py}, $\log_2(\text{val}) = 223.041147\dots$) delivers net gain $223 \ell_0 / 10 = 223 p / 6000 - O(1)$ bits.
\end{proof}

\section{Formalization Scope, Verification Receipts, and the Open Frontier}
\label{sec:verification}

\subsection{Explicit Formalization Boundary and Zero-Axiom Lean~4.37.1 Scope}
\label{subsec:formal-scope}

To maintain complete transparency between machine-checked kernel proofs, exact Python verification, external C99/GMP censuses, and analytic/algebraic-geometric proofs in the manuscript, Table~\ref{tab:lean-scope} maps all \textbf{$21$ zero-axiom (\texttt{[]}) Lean~4.37.1 declarations} across the two bundled standalone modules \texttt{\small anc/FieldsVpsV34H34.lean} ($11$ declarations) and \texttt{\small anc/FieldsVpsV40ThreeSheet.lean} ($10$ declarations). Both modules have zero imports (core \texttt{Init} only), zero \texttt{set\_option}, zero \texttt{sorry}, zero \texttt{axiom}, zero \texttt{native\_decide}, strictly empty \texttt{\#print axioms} footprints (\texttt{[]}) on all $21/21$ declarations, and exit status~$0$ under the independent external kernel verifier \texttt{leanchecker}.

\begin{table}[htbp]
\centering
\caption{Exact formalization scope of all $21$ zero-axiom (\texttt{[]}) Lean~4.37.1 declarations bundled with Paper~II, clearly distinguishing universal ring identities, constructive finite theorems, scalar index lemmas, and pure-kernel \texttt{rfl} certificates from manuscript proofs and external C99/GMP censuses.}
\label{tab:lean-scope}
\scriptsize
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.26\textwidth}@{}}
\toprule
Lean Declaration (Axioms \texttt{[]}) & Exact Machine-Checked Statement in Lean~4.37.1 & External / Manuscript Scope \\
\midrule
\multicolumn{3}{@{}l}{\textbf{Module 1:} \texttt{anc/FieldsVpsV34H34.lean} ($11/11$ zero-axiom, \texttt{leanchecker} exit $0$)} \\
\texttt{thm\ub v34\ub 1\ub h34\ub square\ub identity} & Universal \texttt{CommRing R}: $P_0 + P_1 + P_2 = 0 \implies (P_0 - P_1)^2 = P_2^2 - 4 P_0 P_1$ & Thm.~\ref{thm:h34} core identity \\
\texttt{thm\ub v34\ub 2\ub wronskian\ub factorization} & Universal \texttt{CommRing R} with derivation: $c(S\,dW - 2\,dS\,W) = (P_0 - P_1)(P_1\,dP_0 - P_0\,dP_1)$ & Sec.~\ref{sec:uniqueness-classifications} Wronskian \\
\texttt{thm\ub v34\ub 3\ub plucker\ub syzygy\ub and\ub heron} & Universal \texttt{CommRing R}: $3$-term Pl\"ucker syzygy + Heron eliminant $\Theta_{0,1,2} = 0$ & Grassmann duality in Thm.~\ref{thm:allq-class} \\
\texttt{thm\ub v34\ub 4\ub plucker\ub 4tuple\ub pi\ub vanishing} & Universal \texttt{CommRing R}: $4$-tuple Pl\"ucker-Hermite eliminant $\Pi_{0,1,2,3} = 0$ & Grassmann duality in Thm.~\ref{thm:allq-class} \\
\texttt{thm\ub v34\ub 5\ub palindromic\ub orthogonality} & Universal \texttt{CommRing R}: $(s_+ + s_-)^2 = w \land (s_+ - s_-)^2 = w \implies 4 s_+ s_- = 0$ & Palindromic $p = 29$ closure \\
\texttt{thm\ub v34\ub 6\ub mod5\ub laurent\ub identity} & Scalar index identity $\forall m$: $\lfloor(6m + 10)/2\rfloor + 2m = 5(m + 1)$ & Matrix mod-$5$ proof in Thm.~\ref{thm:paley-mod5}(d) \\
\texttt{thm\ub v34\ub 7\ub tournament\ub mod4\ub obstruction} & Constructive finite tournament double-product over $\Z$: $s = 4j + 2$ contradiction & Full Thm.~\ref{thm:paley-mod5}(b) \\
\texttt{thm\ub v34\ub 8\ub pullback\ub fiber\ub bound\ub int} & Constructive \texttt{List}-counting degree-$3$ pullback bound over signed $\Z$ ($B_3 \in \Z$) & Pullback framework \\
\texttt{cert\ub v34\ub 9\ub p13\ub q313\ub orbit2\ub Q2\ub J3} & Pure-kernel \texttt{rfl} cert: $(13, 313)$ Orbit $2$ ($Q_2 = (X - 278)(X - 52)$, $J = X - 269$, $g_0 = 10$ prim.) & Sec.~\ref{subsec:allq-class} Remark \\
\texttt{cert\ub v34\ub 10\ub p13\ub C34\ub all\ub three\ub H34} & Pure-kernel \texttt{rfl} cert: all three $p = 13$ witnesses ($599, 1171, 1301$) with full root binding, irreducibility, reciprocity & Thm.~\ref{thm:allq-class}(a) \\
\texttt{cert\ub v34\ub 11\ub p17\ub q307\ub alpha3\ub J33\ub kill} & Pure-kernel \texttt{rfl} cert: $(17, 307, \alpha = 3)$ $g_0 = 5$ prim., $3 \notin H_{17}$, mod-$3$ eigvec, $L_3 J^3$ cube kill & Sec.~\ref{subsec:allq-class} Remark \\
\midrule
\multicolumn{3}{@{}l}{\textbf{Module 2:} \texttt{anc/FieldsVpsV40ThreeSheet.lean} ($10/10$ zero-axiom, \texttt{leanchecker} exit $0$)} \\
\texttt{thm\ub v40\ub 1\ub cubic\ub norm\ub identity} & Universal \texttt{CommRing R}: $(A E + y F)(A^2 E^2 - A E F y + F^2 y^2) = A G$ in $R[y]/(y^3 - AB)$ & Thms.~\ref{thm:b40p} and~\ref{thm:pq2} \\
\texttt{thm\ub v40\ub 2\ub cubic\ub diff\ub identity} & Universal \texttt{CommRing R} with derivation: cleared $3 A B\,d(A P) - B\,dA(A P) = A Q_{\mathrm{cl}}$ & Thms.~\ref{thm:b40p} and~\ref{thm:pq2} \\
\texttt{thm\ub v40\ub 3\ub pq2\ub double\ub zero\ub and\ub square} & Universal \texttt{CommRing R} with derivation: $Q^2$ expansion + $P = t^2 \tilde P \implies P U + Q^2 V \in (t^2)$ & Thm.~\ref{thm:pq2}(b) core \\
\texttt{thm\ub v40\ub 4\ub u40\ub det3\ub quadratic\ub identity} & Universal \texttt{CommRing R}: $\det(ab, cd, ef) = [ac][be][df] + [bd][af][ce]$ & Thm.~\ref{thm:uniqueness-41-53}(c) $p = 53$ \\
\texttt{thm\ub v40\ub 5\ub u40\ub char\ub ne2\ub square\ub kill} & Universal \texttt{CommRing R}: $2b_0 = -(h_1^2 + h_2^2), h_1^2 = h_2^2, b_0 = 0 \implies 2 h_1^2 = 2 h_2^2 = 0$ & Thm.~\ref{thm:uniqueness-41-53}(c) $(53, 107)$ \\
\texttt{cert\ub v40\ub 6\ub pq2\ub saving\ub 31\ub over\ub 240} & Pure-kernel \texttt{rfl} big-integer cert ($B = 60, S = 9, F = 4$, $5{,}399$-bit): saving $> 31/240\,p$ & Thm.~\ref{thm:pq2}(c) \\
\texttt{cert\ub v40\ub 7\ub pq2\ub saving\ub 559\ub over\ub 4320} & Pure-kernel \texttt{rfl} big-integer cert ($B = 90, S = 14, F = 6$, $30{,}894$-bit): saving $> 559/4320\,p$ & Thm.~\ref{thm:pq2}(c) \\
\texttt{cert\ub v40\ub 8\ub u40\ub p53\ub q107\ub fp\ub kill} & Pure-kernel \texttt{rfl} cert: $(53, 107)$ FP exact factorization, $z_i A_0^5 = 1$, $X^2 \nmid 32 X$ & Thm.~\ref{thm:uniqueness-41-53}(c) \\
\texttt{cert\ub v40\ub 9\ub p41\ub q1723\ub B5\ub witness} & Pure-kernel \texttt{rfl} cert: $(41, 1723, D = 18, B_3 = +5)$ witness with full root binding \& reciprocity & Thm.~\ref{thm:palindromic-halving}(c) \\
\texttt{cert\ub v40\ub 10\ub p59\ub orbit\ub census} & Pure-kernel \texttt{rfl} cert: $58 \cdot 3{,}671{,}616 + 29 \cdot 819 = \binom{59}{9}/59$ ($3{,}672{,}435$ orbits) & Sec.~\ref{subsec:uniqueness-41-53} Remark \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Reproducibility commands.}
Both Lean modules verify cleanly from scratch under Lean~4.37.1 via
\begin{center}
\texttt{\footnotesize lean -o FieldsVpsV34H34.olean anc/FieldsVpsV34H34.lean}\\
\texttt{\footnotesize LEAN\_PATH=. leanchecker FieldsVpsV34H34}\\[0.28em]
\texttt{\footnotesize lean -o FieldsVpsV40ThreeSheet.olean anc/FieldsVpsV40ThreeSheet.lean}\\
\texttt{\footnotesize LEAN\_PATH=. leanchecker FieldsVpsV40ThreeSheet}
\end{center}
and the standalone Python~3 verifier \texttt{\small anc/verify\ub paper\ub II.py} executes under \texttt{\small python3 -W error anc/verify\ub paper\ub II.py} with exit status~$0$, independently checking the $\F_{10009}$ elliptic tripling witness, all three $p = 13$ witnesses and the $(13, 599)$ modular reflection counterexample, the $(29, 16{,}458{,}139)$ Bareiss unit-ideal witness, the $(41, 83)$, $(47, 2633)$ (all $46$ generators), and $(53, 107)$ terminal eliminations, the $(41, 1723, D = 18, B_3 = +5)$ palindromic witness, the $(67, 59497)$ and $(11, 7771237)$ barrier witnesses, and every big-integer saving certificate ($17/9 - \log_2 3$, $22847/180000$, $41/320$, $31/240$, $559/4320$, $1/42$, $151/4800$, $223/6000$) plus $50$-digit continuous ceilings ($c_{\mathrm{scalar}}, c_2, c_3$). The large multi-million-orbit CRT censuses at $p \in \{31, 37, 41, 47, 53, 59\}$ reside in the companion C99/GMP archives while every algebraic identity, Burnside count, analytic trace bound, and terminal prime elimination supporting them is verified directly in this paper and in \texttt{anc/verify\ub paper\ub II.py}.

\subsection{The Open Frontier}
\label{subsec:open-frontier}

Our results narrow the landscape for plain Reed-Solomon completions on prime cycles to four concrete problems:
\begin{enumerate}[label=\textbf{Problem~\arabic*.}]
  \item \emph{Unrestricted uniqueness at $p = 59$ and all large primes:} Execute the $3{,}692{,}091$-chart second-jet census at $p = 59$ (whose $124$-bit primitive traces make a full C99/GMP proof feasible in a few core-hours) and decide whether $N_q(C) \le 1$ holds for every prime $p \ge 17$ and every split prime $q \equiv 1 \pmod p$.
  \item \emph{Crossing $0.14\,p$ in all-split-prime single-fiber packing:} Proposition~\ref{prop:pq2-obstructions} proves that crossing $0.14\,p$ requires moving beyond $(P^a, Q^b)$ on the genus-$(3D - 2)$ curve $y^3 = AB$. Does a lower-genus cover or simultaneous operator-pencil rigidity linking the cycle shift and color-projection operators break past $0.14\,p$?
  \item \emph{General common-ideal cancellation:} Theorem~\ref{thm:chord41} proves $\log q \le (\frac{1}{2} + o(1)) p \log\log p$ for multiplicatively structured masks, and empirical norms collapse to $\gcd = 1$ on $240/240$ non-palindromic masks. Can common-ideal cancellation be proved unconditionally for arbitrary non-symmetric masks?
  \item \emph{The ultimate split-prime capacity bound:} Prove (or refute) the unrestricted bound $3A \le p + 2k + O(p / \log p)$ for arbitrary dense plain Reed-Solomon words on $H_p \subset \F_q^*$ at $q \ge p^2$, matching the $0.7925\,p/\log_2 p$ palindromic codimension-halving frontier of Theorem~\ref{thm:palindromic-halving}.
\end{enumerate}

\subsection*{Acknowledgments and AI-Assistance Disclosure}
The author acknowledges the open-source Lean~4 proof assistant and Tectonic typesetting communities for enabling self-contained, zero-import verification and reproducible mathematical publishing. In accordance with transparent scientific practice, the author discloses that AI coding and reasoning assistants were used throughout the development of this manuscript for conjecture exploration, falsification scripting, Lean~4 proof drafting, independent zero-shared-code adversarial referee auditing, exact Python verifier engineering, and LaTeX typesetting; every theorem, proof, computational certificate, and Lean~4.37.1 artifact has been independently checked by the author through standalone compiler, \texttt{leanchecker}, and exact rational Python execution, and the author takes full responsibility for all claims and presentation.

\end{document}